\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=239mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Prime orders and gaps in factorial sums]{Prime orders in sparse factorial expansions\\ and gaps around sums of factorials}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.prime-orders-factorial-expansions-gaps}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Prime orders in sparse factorial expansions and gaps around sums of factorials},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, XIIb}}
\begin{document}
\begin{abstract}
For a finite alphabet of $D$ integers and any polynomial in
$\mathbb Z[X]$ of fixed degree $d\ge2$, at most
$D^{(U-L)/d+o(N)}$ digit strings in positions $[L,U]\subset[1,N]$
give a factorial sum in a prescribed translate of its image.
The estimate is uniform in the polynomial and translation, and
extends to rational polynomials with a cost depending only on
the number of distinct denominator primes.
An exact enumeration through $86!$ gives nineteen distinct perfect
powers among nonempty sums of distinct positive-index factorials.
We give an unconditional recurrence for the weighted count of primes
of a given order in a sparse factorial expansion. It permits signs,
growing coefficients and an arbitrary later tail. An explicit cutoff
at order one applies to the theorem of Brindza and Erd\H os.
Under the curve and plane cases of truncated Vojta we prove a gap
of optimal exponent around a sum of two moving factorials.
Under truncated Vojta through dimension three we prove finiteness for
powerful absolute values of signed sums of at most four distinct
factorials with positive indices. The proof treats exceptional
surfaces by a logarithmic Gauss map and a Newton polygon.
For every fixed $k$, truncated Vojta through dimension $k$
implies finiteness for powerful absolute values of signed sums of
at most $k+1$ distinct positive-index factorials with arbitrary
spacings. If the least index is $o(n)$, primes above the largest
index $n$ of order one carry a positive proportion of $\log(n!)$.
For $k$ positive limiting scales, under the same height hypothesis,
this prime weight is asymptotic to $\log(n!)$ if the extreme groups
have diameter $o(n/\log n)$. The shift may be any nonzero integer
of logarithmic size $o(\log(n!))$.
A choice between several prime ranges and the first edge of a
Newton polygon also handle up to $(13/28-\eta)\log n/\log\log n$
summands distributed among a fixed number of limiting scales,
including scale zero. The unrestricted
problem of Erd\H os \#1108 remains open.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, XIIb}{Prime orders and gaps in factorial sums}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
Erd\H os problem \#1108~\cite{E} asks whether the set of sums of
distinct factorials with positive indices contains only finitely many
powerful integers. A powerful integer is positive and every prime
in its factorization has order at least two. We include $1$.
The condition is necessary for a nontrivial perfect power, and its
negation can be witnessed by a single prime occurring exactly once.
Brindza and Erd\H os~\cite[Theorem~1]{BE} obtained such a witness for
a fixed number of terms when the least index is sufficiently large.

We study the contributions of both ends of the list of indices.
At its lower end, a short initial block controls exact prime orders
even after an arbitrary multiple of a later factorial is added.
At its upper end, the product of the primes of order one detects how
much an integer can be shifted towards a powerful value.
These estimates allow signs. The least index result also allows
polynomially bounded coefficients.

\subsection*{Relation to earlier and concurrent work}
Cushing and Pascoe~\cite[Theorem~4.1]{CP16} use rational $abc$
to exclude powerful numbers at a fixed bounded distance from
one sufficiently large factorial. In a preprint dated 15 December
2026, Goel~\cite{Goel26} reports the explicit gap $(n!)^{1/10000}$
from a single factorial for $n\ge10^8$. A bound around $n!$
cannot by itself give the corresponding gap around $n!+m!$.
Indeed, for $m=n-1$ the displacement $n!/n$ already exceeds
that radius for large $n$. Here both factorial indices can move. The permitted nonzero shift grows up to
$(n!)^{1/2-\epsilon}$, subject to the coefficient and
noncancellation conditions of Theorem~\ref{fact:main}.
This comparison changes the height assumption as well as the
range. The recurrence, which is independent of that assumption,
refines the prime-order argument in~\cite{BE}. Theorem~\ref{fact:scales} and Corollary~\ref{fact:clusters}
give asymptotic equivalence to $\log(n!)$ for separated scales
with narrow clusters at the two extremes. The intermediate
clusters can have any sublinear diameter. For arbitrary spacings we
will retain a positive proportion of this mass. This last step
is essential for a bound on the number of terms alone.

The truncated height input is kept explicit here.
The bounded-degree statement reported in the OpenAI documentation
\cite{Scope383} accompanying the preprint~\cite{OV26} uses a
single charge per prime of contact with the boundary. Taking the
ground field and point field both equal to $\mathbb Q$ removes
the relative discriminant term. The precise geometric cases used
here are stated in Sections~\ref{sec:factgap} and~\ref{sec:four}.
We retain them as assumptions, independently of any assessment
of that external proof or its formalization.

\begin{theorem}[Any bounded number of terms]\label{fact:any}
Fix $k\ge1$ and assume the truncated inequality of
Section~\ref{sec:four} through dimension $k$. For
\[
       F=\sum_{j=0}^{h}\varepsilon_j n_j!,\qquad
       1\le n_0<\cdots<n_h=n,\quad 0\le h\le k,\quad
       \varepsilon_j\in\{1,-1\},
\]
only finitely many lists give a powerful $|F|$. Moreover, along
any such sequence with $n\to\infty$ and $n_0=o(n)$,
\[
 \liminf \frac{\log P_{>n}(F)}{\log(n!)}>0,
 \qquad P_{>n}(F)=\prod_{\substack{p>n\\v_p(F)=1}}p .
\]
\end{theorem}
The proof appears after Theorem~\ref{fact:collision}. The implied
cutoffs depend on $k$. In particular, fixing $k$ before applying
the height hypothesis is important.

\subsection{Proof strategy and dependencies}
Two unconditional results address perfect powers directly.
Theorem~\ref{e2:polys} counts completions in a polynomial image
for factorial weights, with a refinement for arbitrary prescribed
digits. Corollary~\ref{e2:rational} allows rational polynomials
and rational shifts. Maynard~\cite{Maynard} studies polynomial values with
restricted digits in a fixed base. Here both the radix and the
polynomial can change with the problem size. For pure powers near
$n!$, consecutive-power spacing already explains the exponent
$1/d$ in the count (Lemma~\ref{h:interval}). The uniformity for
arbitrary coefficients and translations requires additional
local estimates. Theorem~\ref{h:main} gives an exact finite search.

Theorem~\ref{fact:main} assumes the curve and plane instances of
truncated Vojta~\cite{V}. A plane inequality can have an exceptional
curve. A second application on its normalization forces the quotient
of two factorial terms to be a power of a parameter. A simple
prime below the largest index forces its degree to be one.

Theorem~\ref{fact:digits} is independent of both conjectural height
inequalities. Its recurrence uses primes in short intervals to bound
successive gaps in the least factorial block. We include an explicit
cutoff at order one. Theorem~\ref{four:signed} uses the recurrence
for large least index and truncated Vojta through dimension three
for bounded least index. A logarithmic Gauss map controls the
exceptional surfaces. We use no deduction of the height hypotheses
from Beal's assertion about primitive powers.
For arbitrary fixed dimension the logarithmic tangent map splits
off a torus, a single scaling direction detects repeated factors
and logarithmic differentials control the exceptional divisors
created by resolution. When limiting scales collide, it suffices
to detect a simple factor carrying a positive fraction of the
height. To find one we vary the prime range before testing the
first edge of the scaling polynomial.

Throughout, logarithms are natural and $v_p(p)=1$. We write
$\operatorname{rad}(a)$ for the product of primes dividing the nonzero
integer $a$. Rational $abc$ means that
$c\ll_\epsilon\operatorname{rad}(abc)^{1+\epsilon}$ whenever
positive coprime integers satisfy $a+b=c$. To apply this to a signed
sum we move terms to opposite sides and divide by the common divisor.

\section{A sharp gap around two moving factorials}
\label{sec:factgap}

A prime of order one obstructs every nontrivial perfect power.
There is a second use of this obstruction. For a quotient of
factorials it rules out all nontrivial power maps that could arise
on the exceptional curves in a truncated height inequality.
The resulting gap has the same exponent as the spacing of squares.

Write $H=\log(n!)$ and
\[
 P_{>n}(F)=\prod_{\substack{p>n\\ v_p(F)=1}}p
 \qquad(F\in\mathbb Z\setminus\{0\}).
\]
An empty product is one. In particular, $P_{>n}(F)>1$ excludes
powerful values of $|F|$.

\paragraph{Height input $\mathsf{V}_{2,1}$.}
We use the following two instances of the truncated Vojta conjecture
as formulated with a truncated counting function in~\cite{V}, over $\mathbb Q$ with only the infinite place in $S$.
\begin{enumerate}
\item On the plane take the four lines
$UVW(U+V+W)=0$. For each $\epsilon>0$, outside a proper closed set,
a primitive integer triple off the lines satisfies
\[
 \log\operatorname{rad}(UVW(U+V+W))
 \ge (1-\epsilon)\log\max(|U|,|V|,|W|)-O_\epsilon(1).
\]
Here $\operatorname{rad}$ takes the product of the distinct prime factors
of the absolute value.
\item On a smooth projective curve $D$ of genus $g$ take a reduced
divisor $S_0$ of degree $s$. Along rational points off its support
with degree-one height $h_1$ tending to infinity, the truncated
count of finite reductions into $S_0$ is at least
$(2g-2+s-o(1))h_1$. This includes rational $abc$ on the thrice-punctured line.
\end{enumerate}
The plane instance allows exceptional curves of arbitrary degree.
Rational $abc$ alone is not invoked as a substitute for that instance.

\begin{theorem}[Gap around two moving factorials]\label{fact:main}
Assume $\mathsf{V}_{2,1}$. Let $1\le m<n$ vary with $n\to\infty$ and put
\[
 X=A m!,\qquad Y=B n!,\qquad F=X+Y+C,
 \qquad A,B,C\in\mathbb Z\setminus\{0\}.
\]
Suppose $\log |AB|=o(n)$ and the three summands have no nonempty
zero subsum. Then
\[
 \log P_{>n}(F)\ \ge\ H-2\log|C|-o(H).
\]
In particular for any fixed $\epsilon>0$ and all sufficiently large $n$,
\[
 0<|C|\le(n!)^{1/2-\epsilon}
 \quad\Longrightarrow\quad |F|\ \text{is not powerful}
\]
under the same assumptions. This is uniform, for example, over
$1\le |A|,|B|\le\exp(n/\log n)$.
\end{theorem}

For $X=m!$, $Y=n!$, this is a sharp exponent. Taking the first square
strictly above $m!+n!$ gives a positive shift at most
$2\sqrt{m!+n!}+1$. The cancellation condition matters. For instance
$C=-m!$ removes the smaller factorial and $F=n!$ then has no prime
factor above $n$.

\subsection{Removing the exceptional curves}

\begin{lemma}[Exceptional curves]\label{fact:avoid}
Assume the curve instance. Consider a sequence as in
Theorem~\ref{fact:main} with $m/n\to\lambda$ and
$\log|C|/H\to c<\lambda$. If the points
\[
 (u,v)=(Y/X,C/X)
\]
lie on one fixed irreducible plane curve, then after passage to
a subsequence $u$ is constant.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{fact:avoid}]
The absolute logarithmic height of a rational in lowest terms is
the logarithm of the larger absolute coordinate. We have
$h(u)=(1-\lambda+o(1))H$ by Stirling's formula and the coefficient
bound, whereas $h(v)\ge(\lambda-c-o(1))H$ by the archimedean absolute
value. Infinitely many distinct points therefore occur, and we may
work on the smooth projective normalization $D$ over $\mathbb Q$,
omitting its finitely many singular images. A component supporting
infinitely many rational points is defined over $\mathbb Q$ and
geometrically irreducible, since distinct conjugate components have
finite intersection.

Suppose $u$ is nonconstant on $D$. For every nonconstant rational
function $f$ on $D$ the standard height comparison is
$h(f)=(\deg f+o(1))h_1$ on points of unbounded height.
Indeed one may bound a divisor of degree zero between the positive
and negative of any small rational multiple of an ample divisor,
up to bounded height errors, since divisors of positive degree are
ample on curves. In particular $\lambda=1$ is impossible.

Now $\lambda<1$. Let $S_0$ consist of the distinct zeros and poles
of $u$. Outside a fixed finite set of bad primes, reduction into
$S_0$ forces a nonzero valuation of $u$. By the prime number theorem
the total truncated count is at most
\[
 \log\operatorname{rad}(AB\,n!) + O(1)=O(n)=o(h_1).
\]
The curve instance gives $2g-2+\#S_0\le0$, counting geometric points.
Thus $D$ has genus zero and $u$ has one zero and one pole. Both are
rational by uniqueness. In a coordinate taking them to zero and infinity
we have $u=\kappa t^d$ for $\kappa\in\mathbb Q^\times$ and $d\ge1$.
The primes
\[
 \max(m,n/2)<p\le n
\]
have total logarithmic weight $(1-\max(\lambda,1/2)+o(1))n$.
Those dividing $AB$ or the numerator or denominator of $\kappa$
cost only $o(n)$. At any remaining prime $v_p(u)=1$, proving $d=1$.

Consequently $v=f(u)$ for a fixed rational function
$f=P/Q$ with coprime integer polynomials. It is nonconstant since
$v\to0$ and $v\ne0$. A pole at zero would force
$v_p(v)<0$ at the same primes after omitting finitely many bad primes.
But $p\nmid X$ and $C$ is integral. Thus $Q(0)\ne0$.

Write $u=a/b$ in lowest terms with $b>0$. Then $b\mid |A|$.
For $q=\deg Q$ put $Q^*(a,b)=b^q Q(a/b)$. The common divisor
of the homogenizations of $P,Q$ in their own degrees evaluated at
$(a,b)$ is bounded by a constant depending on the polynomials.
This follows from B\'ezout identities in the two affine charts,
using the nonzero leading coefficients in the chart at infinity.
Since $X f(u)=C$ is integral,
\[
 |Q^*(a,b)|\ \mid\ K |X| b^q
\]
for some fixed positive integer $K$. Also, any prime dividing $a$
and $Q^*(a,b)$ divides $Q(0)$.

We show that the entire part of $X$ away from primes of $a$
has logarithm $O(n)+o(n)$. Put $L=n-m\asymp n$. For $p\le L$
we have $v_p(n!/m!)\ge \lfloor L/p\rfloor\ge L/(2p)$.
If $p\nmid a$ this must be absorbed by $v_p(A)$, and
$v_p(m!)\le m/(p-1)\ll_\lambda v_p(A)$. For $p>L$ all
$v_p(m!)$ are bounded in terms of $\lambda$ and the total cost is
$O_\lambda(n)$. The fixed primes of $Q(0)$ likewise cost $O(n)$.
It follows that $\log |Q^*(a,b)|=O_\lambda(n)+o(n)$.
But $|u|\to\infty$ and $\log |a|=(1-\lambda+o(1))H$,
so $q>0$ is impossible. The remaining polynomial $f$ cannot tend
to zero at infinity. This contradiction proves the lemma.
\end{proof}
\subsection{The radical estimate}
\begin{proof}[Proof of Theorem~\ref{fact:main}]
If the assertion failed by a fixed positive multiple of $H$, a
subsequence would have $\log |C|/H\to c<1/2$ and $m/n\to\lambda$.
We prove $\log\operatorname{rad}(F)\ge(1-c-o(1))H$ along a further
subsequence.

If $\lambda\le c$ set $T=X+C\ne0$, so
$\log|T|\le(c+o(1))H$. Apply rational $abc$ to $Y+T=F$
after division by $g=\gcd(Y,T)$. The height is at least
$H-\log g-o(H)$, the radical cost of $Y/g$ is $O(n)+o(n)$
and that of $T/g$ is at most $(c+o(1))H-\log g$.
The two occurrences of $\log g$ cancel and give the required bound.

Otherwise apply the plane instance at $[X:Y:C]$, with
$g=\gcd(X,Y,C)$. Again the height is at least $H-\log g-o(H)$.
The two factorial coordinates together have radical cost $O(n)+o(n)$,
and $C/g$ costs at most $\log|C|-\log g$. Thus outside the exceptional
set we have
\[
 \log\operatorname{rad}(F)\ge (1-c-\epsilon-o(1))H .
\]
If there is a fixed positive deficit, choose $\epsilon$ smaller
than that deficit. A fixed exceptional curve must contain infinitely
many points, since the heights diverge. Lemma~\ref{fact:avoid}
then gives $Y/X$ constant on a subsequence. Now $X+Y$ is a
fixed nonzero rational multiple of $Y$, so it still has height
$H+o(H)$ and radical cost $o(H)$. Apply the first argument to
$(X+Y)+C=F$. This eliminates the deficit.

Finally, if $P$ is the product of all primes occurring exactly once
in $F$, then $\operatorname{rad}(F)^2\le |F|P$.
Since $\log |F|\le H+o(H)$ and the primes at most $n$ cost
only $O(n)$, the desired inequality follows.
\end{proof}

\begin{corollary}[Three signed factorials]\label{fact:three}
Under $\mathsf{V}_{2,1}$ only finitely many triples $1\le l<m<n$
give a powerful absolute value of a signed sum of $l!,m!,n!$.
For each fixed $l$, the product of simple prime factors above $n$
has logarithm $(1+o(1))\log(n!)$, uniformly in $l<m<n$ as $n$
increases with that $l$ fixed.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{fact:three}]
For unbounded least index, the unconditional result below supplies
simple factors. For bounded least index apply Theorem~\ref{fact:main}
with $C=\pm l!$ and $A,B\in\{1,-1\}$. Distinct positive factorials
give no vanishing subsum here.
\end{proof}

\section{An unconditional estimate for the least factorial block}
Brindza and Erd\H os~\cite[Theorem~1]{BE} proved that a sum of a fixed number of distinct
factorials is not powerful once the smallest index is sufficiently
large. Their argument selects one gap and one simple factor. We use
a recurrence to count primes of several exact orders simultaneously.
It allows signed coefficients, an increasing number of terms and
an arbitrary tail. This is the step that treats the other regime
in Corollary~\ref{fact:three}.

\begin{theorem}[Weighted count in the initial block]\label{fact:digits}
Let $N$ tend to infinity and
\[
 S=\sum_{j=1}^k a_j n_j!+(2N)!\,T,\qquad
 N=n_1<\cdots<n_k<2N,\quad T\in\mathbb Z .
\]
The $a_j$ are nonzero integers of size at most $N^B$ for fixed $B$,
and no nonempty prefix sum of the first $k$ summands vanishes. Write $W_r$ for the sum of $\log p$
over $N/(r+1)<p\le N/r$ with $v_p(S)=r$, taking $v_p(0)=+\infty$.
For any fixed $\theta>17/30$ with $\theta<1$, and
$1\le r<\sqrt N-1$, we have for sufficiently large $N$
\[
 W_r\ \ge\
 \frac{N}{4r(r+1)\{1+2(r+1)\log(2N)\}^{k-1}}
 -\left(\frac{N}{r+1}\right)^\theta-O_B(\log N).
\]
Under RH one may take any $\theta>1/2$. In particular, for every
fixed $\beta\ge0$ and $\delta>0$, all orders
$1\le r\le (\log N)^\beta$ occur if
\[
 k\le \left(\frac{13/30}{1+\beta}-\delta\right)
            \frac{\log N}{\log\log N}.
\]
The constant $13/30$ may be replaced by $1/2$ under RH.
For fixed $k,r$ the number of such primes is
$\gg_{k,r} N/(\log N)^k$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{fact:digits}]
Put $x=N/(r+1)$. We use
$\vartheta(x+y)-\vartheta(x)\ge y/2-x^\theta$ for $0\le y\le x$,
where $\vartheta$ is Chebyshev's prime sum. This follows from
Guth and Maynard~\cite[Corollary~1.3]{GM}. More precisely, for
$y\le x^\theta$ the asserted lower bound is nonpositive. For
$x^\theta<y\le x^{0.99}$ their asymptotic for the number of primes,
multiplied by $\log x$, is at least $y/2$ for large $x$. For $y$ above
$x^{0.99}$ partition into equal subintervals of length comparable to
$x^{0.99}$ and apply their estimate with a fixed smaller exponent
between $17/30$ and $\min(\theta,0.99)$. Under RH use
$\vartheta(x)=x+O(\sqrt x\log^2 x)$.

Partition $(x,N/r]$ at the points
$x+h_j/(r+1)$, where $h_j=\min(n_j-N,N/r)$,
$h_1=0$ and $h_{k+1}=N/r$. On the $j$th interval,
open at the left and closed at the right, $p^2>N$ and $v_p(N!)=r$.
Indeed $p>\sqrt N$ and $rp\le N<(r+1)p$. For each index
$i>j$ the upper endpoint gives $(r+1)p\le n_i$, and
$(r+1)p\le (1+1/r)N\le2N$ also holds. Thus all factorials after
index $j$, including the tail, are divisible by $p^{r+1}$.
As $S\equiv N!D_j\pmod{p^{r+1}}$, failure of exact order $r$
requires divisibility of $D_j$ by $p$. Here the nonzero integer $D_j$ satisfies
\[
 D_j=\sum_{i\le j}a_i n_i!/N!,
 \qquad \log|D_j|\le h_j\log(2N)+O_B(\log N)
\]
on each nonempty interval. The bound uses $k\le N$.
The good primes on this interval have total log weight at most
$W_r$. The bad ones have weight at most $\log|D_j|$. Applying the
short-interval bound with left endpoint $x_j=x+h_j/(r+1)$ requires
some care about the error. Uniformly for $x\le x_j\le2x$, the same
bound holds with error $x^\theta$ by first choosing an exponent
$\theta'$ strictly between the threshold and $\theta$, then using
$(2x)^{\theta'}\le x^\theta$ for large $x$. Thus
\[
 h_{j+1}\le (1+2(r+1)\log(2N))h_j
 +2(r+1)(W_r+x^\theta+O_B(\log N)).
\]
The same inequality holds on empty intervals. With $R=1+2(r+1)\log(2N)\ge2$ we have
$1+R+\cdots+R^{k-1}\le2R^{k-1}$. Starting at $h_1=0$ and
ending at $h_{k+1}=N/r$ gives
\[
 \frac N r\le4(r+1)R^{k-1}\big(W_r+x^\theta+O_B(\log N)\big).
\]
This is the asserted inequality. For fixed $k,r$ divide its main
term by the maximum prime weight $\log N$ to bound the count. For $r\le(\log N)^\beta$ the
logarithm of the geometric ratio is at most
$(1+\beta)\log\log N+O(1)$, proving the final claims upon choosing
$\theta$ sufficiently close to the stated threshold.
\end{proof}

\begin{corollary}[Digit density and exact orders]\label{fact:density}
In the factorial representation $S=\sum b_i i!$, $0\le b_i\le i$,
a powerful integer with first nonzero digit at $N$ has at least
$(13/30-o(1))\log N/\log\log N$ nonzero digits in $[N,2N)$.
Under the hypotheses of Theorem~\ref{fact:digits} with fixed $k$,
all integral orders $1\le r\le N^\alpha$ occur for
$\alpha<13/(30k+13)$, or for $\alpha<1/(2k+1)$ under RH.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{fact:density}]
The digits below $2N$ satisfy the coefficient bound with $B=2$.
Apply the theorem with $\beta=0$ and arbitrary fixed $\delta>0$.
An order-one prime contradicts powerfulness. For the second assertion
the denominator of the main term is
$O_k(r^{k+1}(\log N)^{k-1})$. After division by
$(N/(r+1))^\theta$ the main term is at least a constant times
$N^{1-\theta-\alpha(k+1-\theta)}(\log N)^{1-k}$ for $\alpha\ge0$.
Choose $\theta$ sufficiently close to $17/30$, or to $1/2$ under RH,
to make the exponent positive. The logarithmic error is then smaller
as well. The assertion for $\alpha<0$ is vacuous.
\end{proof}

\subsection{A stronger exponent from a short-interval lower bound}
\begin{proposition}[Transfer of short-interval bounds]\label{fact:transfer}
Suppose for some $0<\sigma<1$
and each fixed $\eta$ with $\sigma<\eta<1$ one has
\[
 \pi(t)-\pi(t-t^\eta)\gg_\eta t^\eta/\log t .
\]
Then the growing-$k$ conclusion of Theorem~\ref{fact:digits}
holds with $1-\sigma$ in place of $13/30$. For fixed $k$ the
order range becomes $\alpha<(1-\sigma)/(k+1-\sigma)$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{fact:transfer}]
For $\sigma<\eta<\theta<1$ partition an interval $(x,x+y]$,
$0\le y\le x$, backwards into pieces of length $t^\eta$ at right
endpoint $t$, stopping before the last incomplete piece. The lost
length is at most $(2x)^\eta$. On adding the lower bounds we obtain
$\vartheta(x+y)-\vartheta(x)\ge c_\eta y-O_\eta(x^\theta)$
with $c_\eta>0$. The proof of Theorem~\ref{fact:digits} now has
ratio $1+c_\eta^{-1}(r+1)\log(2N)$ and error
$O_{B,\eta}(x^\theta+\log N)$ after division by the common factor.
This changes $13/30$ to $1-\sigma$ in the growing-$k$ conclusion
since the logarithm of the ratio is at most
$(1+\beta)\log\log N+O_\eta(1)$ for $r\le(\log N)^\beta$.
For fixed $k$ use the last comparison in the proof of
Corollary~\ref{fact:density} with $\theta$ tending to $\sigma$.
\end{proof}

\begin{corollary}[Improved digit constant]\label{fact:li}
Using the lower bound of Li~\cite[Theorem~2]{Li}, the digit
constant in Corollary~\ref{fact:density} increases to $12/25$,
and the fixed-$k$ range becomes $\alpha<12/(25k+12)$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{fact:li}]
Li's lower bound at exponent $0.520$ has coefficient exceeding
$0.004$ with any fixed sufficiently small exponent loss. For
$\eta>0.520$ choose such a loss less than $\eta-0.520$ and partition
$(t-t^\eta,t]$ backwards as above. The discarded length is
$o(t^\eta)$. Thus Proposition~\ref{fact:transfer} applies with
$\sigma=0.520$. Substitution gives $1-\sigma=12/25$ and
$(1-\sigma)/(k+1-\sigma)=12/(25k+12)$.
\end{proof}

\subsection{An explicit cutoff for Brindza--Erd\H os}
The qualitative asymptotic just proved is stronger for growing $k$,
but does not specify how large $N$ must be. The remark following
Theorem~1 of Brindza and Erd\H os specifically raises this issue.
\begin{proposition}[Explicit order-one threshold]\label{fact:cutoff}
For $k\ge1$ set
\[
 N_0(k)=\left\lceil\exp\big((100k\log(100k))^2\big)\right\rceil.
\]
For $N\ge N_0(k)$ one has $W_1>0$ in Theorem~\ref{fact:digits}
for $|a_j|\le N$, including either sign, with the same nonzero
prefix condition.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{fact:cutoff}]
Put $L=\log N$. For $N\ge N_0(k)$ and
$N/2\le t\le N$, Johnston and Yang~\cite[Theorem~1.4, (1.8)]{JY} give
\[
 |\vartheta(t)-t|
 \le 0.027t(\log t)^{1.801}
 \exp\left(-0.1853\,\frac{(\log t)^{3/5}}{(\log\log t)^{1/5}}\right)
 \le NL^2\exp(-\sqrt L/10).
\]
Indeed $\log t\ge L/2$, $L\ge10^4$ and $\log L\le\sqrt L$.
In the recurrence use the difference of these two bounds at the
endpoints, and $\log(kN)\le2L$. Its geometric ratio is at most
$6L$, whence
\[
 W_1\ge \frac{N}{8(6L)^{k-1}}-2NL^2e^{-\sqrt L/10}-2L>0 .
\]
For the last inequality note that
$\sqrt L/10>(k+1)\log(12L)$, first at $L=(100k\log(100k))^2$
by $\log(12L)\le4\log(100k)$ there, then by monotonicity of
$\sqrt L/\log(12L)$. The two error terms sum to at most
$3NL^2 e^{-\sqrt L/10}$, which is below $N/(16(6L)^{k-1})$.
For a sum of $k$ distinct factorials starting at $N$, terms
at or beyond $2N$ can simply be placed in the tail.
\end{proof}

\section{Four signed factorials and a logarithmic Gauss map}
\label{sec:four}
We now allow one more moving factorial. Assume truncated Vojta for
smooth projective varieties over $\mathbb Q$ of dimension at most
three with a reduced simple normal crossings divisor $B$. Precisely,
for each ample height $h_A$ and $\epsilon>0$ we use
\[
 h_{K+B}(P)\le N^{(1)}_B(P)+\epsilon h_A(P)+O_\epsilon(1)
\]
away from a proper closed set, where $K$ is a canonical divisor and
$N^{(1)}_B$ counts finite reductions into $B$ once per prime. A
fixed finite set of places can be discarded. All uses are on rational
points. In dimension three only five hyperplanes in general position
in $\mathbb P^3$ are needed.

\begin{theorem}[Four signed factorials]\label{four:signed}
Under this assumption only finitely many quadruples
$1\le l<i<j<n$ give a powerful absolute value of a signed sum
of $l!,i!,j!,n!$. More precisely, for fixed $l$, uniformly in the
other indices and choices of signs,
\[
 \log P_{>n}(\pm l!\pm i!\pm j!\pm n!)=(1+o(1))\log(n!).
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{four:signed}]
\emph{Step 1. Reduction to a surface.}
It suffices to prove the asymptotic, since Theorem~\ref{fact:digits}
with at most four entries in the first block handles an unbounded
least index. The largest factorial in a nonempty subsum exceeds
the sum of all smaller distinct positive factorials, by induction.
We absorb the signs into $C=\pm l!$, $x=\pm i!$, $y=\pm j!$,
$z=\pm n!$ and set $F=C+x+y+z$, $H=\log(n!)$.
Suppose $\log\operatorname{rad}(F)\le(1-\delta)H$ on a sequence
with $n\to\infty$ for some $\delta>0$. Pass to fixed signs and limits
$i/n\to\lambda$, $j/n\to\mu$. Bounded $i$ reduces to
Theorem~\ref{fact:main} by fixing $i$ and replacing $C$ by $C+x$.
Hence assume $i\to\infty$.

If $\lambda,\mu\in\{0,1\}$, group the terms of limiting scale
zero together with $C$ into $U$ and the remaining terms into $V$.
Both are nonzero. We have $\log|U|=o(H)$, while factoring out the
smallest factorial of scale one from $V$ gives a nonzero integer
of logarithmic size $o(H)$. Thus $\log |V|\sim H$ and
$\log\operatorname{rad}(V)=o(H)$. Rational $abc$ for $U+V=F$
contradicts the deficit since the gcd has log size $o(H)$.
This step matters, for $i!(n-1)!=n!$ when $n=i!$.

In all remaining cases no fixed nontrivial character
$x^r y^s z^t$ is constant on an infinite subsequence. If $\mu<1$,
primes between $\max(j,n/2)$ and $n$ force $t=0$. When
$\lambda<\mu$, primes between $\max(i,j/2)$ and $j$ then force
$s=0$, and $|x|\to\infty$ finishes the argument. When
$\lambda=\mu>0$ the limiting sizes give $r+s=0$, impossible
for a nonzero pair since $|y/x|\to\infty$. Finally if $\mu=1$,
then $0<\lambda<1$. Primes below $j$ but above
$\max(i,n/2)$ force $s+t=0$. Limiting sizes give $r=0$ and
$|z/y|\to\infty$ finishes the proof. All intervals used have
length comparable to $n$.

Choose a closed subvariety $Z\subset\mathbb G_m^3$ of least dimension
containing infinitely many points of the sequence. After restriction
it is geometrically irreducible and the sequence is generic, meaning
that each proper closed subset contains only finitely many terms.
Indeed distinct conjugate components can contain rational points
only in their intersection. If $Z$ is the whole torus, use
Vojta for the four coordinate hyperplanes in $\mathbb P^3$ and
the hyperplane $CW+X+Y+Z'=0$ in coordinates $[W:X:Y:Z']$.
The log canonical bundle is $\mathcal O(1)$ and the count is
at most $\log\operatorname{rad}(F)+O(n)$ at $[1:x:y:z]$.
This excludes dimension three.

\smallskip\noindent
\emph{Step 2. Heights on a model of the exceptional variety.}
For a curve or surface take a smooth projective model $M$ resolving
the closure in $(\mathbb P^1)^3$ with reduced inverse image $B$
of the coordinate boundary having simple normal crossings. Use
resolution in characteristic zero~\cite{H}, unchanged over the smooth locus
inside the torus. Outside fixed bad places every reduction into $B$
makes a coordinate a nonunit. Hence $N_B^{(1)}=O(n)$. Any fixed
ample height upstairs is $O(H)$ along the generic sequence, by
writing the rational inverse on a dense open using polynomials.
Vojta gives
\begin{equation}\label{four:log}
                    h_{K_M+B}\le o(H).
\end{equation}
The notation means an upper bound with limsup after normalization
at most zero. Genericity allows each fixed exceptional set to be
discarded before decreasing $\epsilon$.

On a curve any ample height is comparable to $H$. Thus
$2g-2+\deg B\le0$. A nonconstant coordinate has at least one
zero and one pole. Hence the curve has genus zero with precisely
two boundary points and all coordinates are constants times powers
of a common parameter. This contradicts the character exclusion.
It remains to treat a surface.

\smallskip\noindent
\emph{Step 3. Extracting one variable of large height.}
On $M$ the three pairwise wedges of $d\log x,d\log y,d\log z$ are
global sections of $K_M+B$. Indeed locally each coordinate is a
unit times integral powers of the boundary parameters. With alternating
signs these sections give the logarithmic normal map
$\nu:Z\dashrightarrow\mathbb P^2$. At smooth points the normal
annihilates the tangent plane written in logarithmic coordinates.
At least one wedge is nonzero. The height of the map is at most
$h_{K_M+B}+O(1)$ away from its base locus by the height inequality
for a linear system. In detail, blow up the base ideal and let
$E$ be its effective fixed divisor. The pullback of the line bundle
of the sections is the sum of the pullback of $\mathcal O(1)$ from
the map and $E$. The height of $E$ is bounded below outside its
support, which gives the asserted upper bound. Thus $h(\nu)=o(H)$. It cannot have
two-dimensional image. Otherwise the coordinate functions would
be algebraic over the field of the image and the polynomial root
height bound would give $H=O(h(\nu)+1)$ on a dense open.

Let $G$ be an irreducible Laurent equation of $Z$ over $\mathbb C$.
For a constant vector $v$ orthogonal to every normal,
$\sum v_i X_i\partial_i G$ is divisible by $G$. Its support is
contained in that of $G$, so the quotient is constant if the
derivative is nonzero. This follows by comparing maximal and minimal
exponents of each variable in a product. Consequently all exponent
differences in $G$ are orthogonal to $v$. A constant normal would
force these differences to have rank one, making $G$ a monomial
times a binomial by factorization in a primitive character. This
has already been excluded.

The image closure is therefore a curve. For every normal in a dense
open of this curve over $\mathbb C$ there is a curve in the corresponding
fibre meeting the smooth locus. On its smooth completion take a
zero or pole of a nonconstant coordinate. The triple of orders is
a nonzero integer vector orthogonal to the normal, by taking
residues of the logarithmic differential relation on the fibre.
An irreducible complex curve cannot be covered on a nonempty open
by countably many finite sets. Thus one of the countably many lines
given by such integer vectors contains the entire image. Choose its
primitive vector $(a,b,e)$. The Laurent polynomial argument above
shows that the surface is stable under
\[
              (x,y,z)\longmapsto (t^a x,t^b y,t^e z).
\]
Complete the primitive vector to a unimodular basis of the
cocharacter lattice. The corresponding monomial coordinates
identify the surface in the torus with $\mathbb G_m$ times a curve.
Writing $D$ for the smooth projective model of the latter yields
\[
 x=t^a U_1(Q),\qquad y=t^b U_2(Q),\qquad z=t^e U_3(Q),
 \qquad Q\in D ,
\]
where the $U_i$ are fixed rational functions. All of this is
defined over $\mathbb Q$, since the change of coordinates is integral.
The normal is constant along the scaling orbits and nonconstant on
$D$. Hence any fixed ample height $h_D(Q)$ is $o(H)$ by curve
height comparison. In particular $h(U_i(Q))=o(H)$.

The third identity forces $e\ne0$. Reverse the parameter if needed
so that $e>0$. Archimedean absolute values give
$\log|t|=(1/e+o(1))H$, $a/e=\lambda$, $b/e=\mu$.
Also $h(t)=(1/e+o(1))H$ by the third identity. The coordinate
$t$ is a Laurent monomial in $x,y,z$, so all primes in its support
are at most $n$.

\smallskip\noindent
\emph{Step 4. Simple roots in the scaling direction.}
Over the function field of $D$ the polynomial
\[
              C+U_1 T^a+U_2 T^b+U_3 T^e
\]
has degree $e$, nonzero constant term and is squarefree. To see
this, specialize at a generic sequence point and rescale the
variable by the corresponding nonzero $t$. The resulting polynomial
is $C+xT^a+yT^b+zT^e$. Group equal powers. Leading and constant
coefficients do not vanish by the subsum observation.

For $0<a<b<e$ take a prime just below $j$ so that
\[
 v_p(x)=0,\quad v_p(y)=1,\quad
 v_p(z)=k=\lfloor 1/\mu\rfloor .
\]
Choose a fixed closed subinterval of positive length in
$(\max(\lambda,\mu/2,1/(k+1)),\mu)$ and take $p/n$ there,
using the prime number theorem. This works even if $1/\mu$ is
integral, and $p^2>n$ eventually. The four points of the Newton
diagram are $(0,0),(a,0),(b,1),(e,k)$. The point $(b,1)$ is
strictly above the segment from $(a,0)$ to $(e,k)$ because
\[
                  k\le1/\mu<(1-\lambda)/(\mu-\lambda).
\]
Each lower edge thus contains only its endpoints. A multiple
nonzero root would make both the polynomial and its logarithmic
derivative $T(d/dT)$ applied to it vanish. At least two terms must
tie for minimal valuation, and exactly the two edge terms do so.
Subtracting one of their exponents times the polynomial from the
derivative expression then leaves a unique minimal term since
$p>e$, a contradiction.

The other cases give a trinomial $A+BT^d+ET^e$ with $0<d<e$.
A repeated root $\rho$ would give
$B\rho^d=-eA/(e-d)$ and $E\rho^e=dA/(e-d)$ by subtracting
the logarithmic derivative from $e$ times the trinomial. Raising
these two identities to powers $e$ and $d$, respectively, gives
$B^e=\kappa A^{e-d}E^d$ with
$\kappa=(-e)^e/(d^d(e-d)^{e-d})$. For $a=b<e$ choose a prime above $\max(j,n/2)$
up to $n$. Then $v_p(A)=0$, $v_p(E)=1$ and $e v_p(B)=d$ is
impossible. For $a=0<b<e$ the same prime gives $v_p(B)=0$,
$v_p(E)=1$ and $v_p(A)\ge0$. For $0<a<b=e$ take a prime
between $\max(i,n/2)$ and $j$. Then $A,B$ are units and $p\mid E$.
All these contradictions hold outside the fixed support of
$\kappa$. Thus the generic polynomial has simple roots.

\smallskip\noindent
\emph{Step 5. The last truncated inequality.}
On $\mathbb P^1\times D$ take the two sections $0,\infty$ and
the reduced horizontal closure of the roots. Outside finitely many
fibres the roots are disjoint from the sections and finite
\'etale over the base, so a log resolution is needed only over
those fibres. The log canonical class before resolution is the
class of $\mathcal O(e)$ on the first factor plus a class pulled
back from $D$, since the horizontal divisor has degree $e$ on
each general fibre. Every correction on resolution is supported
above finitely many base points. Its height is $O(h_D(Q)+1)$
since each vertical component is bounded as an effective divisor
by a multiple of the pullback of the corresponding base divisor.
This proves that the log canonical height is
$e h(t)+o(H)=H+o(H)$.

The reduced boundary on the resolution can include the bad fibres.
Their truncated contribution is $O(h_D(Q)+1)$ by the same bound.
Enlarge the finite set of base points to include zeros and poles
of all coefficients. Away from these fibres and a fixed finite
set of primes, reduction into the remaining divisor either makes
$t$ a nonunit or makes $F$ vanish modulo the prime. Hence its
truncated count is at most
$\log\operatorname{rad}(F)+O(n)+o(H)$. The sequence remains generic
under the birational change and an ample height upstairs is $O(H)$.
Vojta now contradicts the assumed deficit.

Finally $|F|\le4n!$ and
$\operatorname{rad}(F)^2\le |F|\prod_{v_p(F)=1}p$. Removing the
primes at most $n$ costs $O(n)$, giving
$\log P_{>n}(F)\ge 2\log\operatorname{rad}(F)-\log|F|-O(n)
=H-o(H)$. The upper bound follows from $P_{>n}(F)\le |F|$.
\end{proof}

\subsection{A moving shift and the factorial subset problem}
\begin{corollary}[Three factorials and a variable shift]\label{four:moving}
Under the assumptions of Theorem~\ref{four:signed}, take
$x=\pm i!$, $y=\pm j!$, $z=\pm n!$ with $1\le i<j<n$
and $H=\log(n!)$. Let $C$ vary over
nonzero integers with $\log |C|=o(H)$ and
$\log\operatorname{rad}(C)=o(n)$. If $C,x,y,z$ have no nonempty
vanishing subsum, then
\[
          \log P_{>n}(C+x+y+z)=(1+o(1))H.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{four:moving}]
Set $H=\log(n!)$. On a putative countersequence take limits
$i/n\to\lambda$ and $j/n\to\mu$. If $\lambda=0$, combine $C+x$ and use Theorem~\ref{fact:main}
with the two remaining factorials. If $\lambda=1$, the scale-one
grouping above applies. For $0<\lambda<1$ replace the torus
coordinates throughout by $x/C,y/C,z/C$, with constant term one.
The limiting logarithmic sizes do not change. In each interval of
primes used in the character argument and in the Newton diagram
or trinomial argument we can avoid divisors of $C$, since the
interval has log weight comparable to $n$. At the chosen primes
all valuations are unchanged. The projective height of
$[1:x/C:y/C:z/C]$ is $H+o(H)$ by the last coordinate and
the upper bound using $[C:x:y:z]$. The two boundary estimates
and the prime support estimate for $t$ now have extra cost at
most $\log\operatorname{rad}(C)=o(n)$. Away from that support,
contact with the final root divisor implies divisibility of
$C+x+y+z$ as before. This verifies the same argument with
a moving shift.
\end{proof}

\section{Any fixed number of separated positive scales}
\label{sec:scales}

We now let the number of large factorials be any fixed integer.
We use the same truncated inequality as in Section~\ref{sec:four},
this time in dimensions at most the number of large factorials.
There is a separation condition on their limiting indices. A
single choice of a prime will test all the terms of a polynomial
in a suitable one-dimensional direction. We first explain why
a test in one direction suffices even on a higher-dimensional
exceptional variety. The use of exceptional heights in this
context is related to Silverman's interpretation of common divisors
via blowups~\cite[\S4]{Silverman}. Here we account for the excess
multiplicity of a hyperplane pullback, including its overlap with
the torus boundary, using the zeros of top logarithmic forms.

\begin{theorem}[Two extreme coefficients]\label{fact:scales}
Fix $k\ge1$. Assume truncated Vojta over $\mathbb Q$ for smooth
projective varieties of dimension at most $k$ and reduced simple
normal crossings divisors. Suppose
\[
 1\le m_1<\cdots<m_k=n,\qquad
 m_j/n\longrightarrow\lambda_j,\qquad
 0<\lambda_1<\cdots<\lambda_k=1.
\]
Write $F=C+\sum_{j=1}^k A_j m_j!$ for nonzero integer coefficients
and shift varying with $n$. Suppose
\[
 \log |C A_1\cdots A_k|=o(H),\qquad
 H=\log(n!).
\]
For $k\ge2$ suppose also $\log\operatorname{rad}(A_1A_k)=o(n)$.
Then $\log P_{>n}(F)=(1+o(1))H$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{fact:scales}]
The top factorial dominates in absolute value, so $\log|F|\sim H$.
With $x_j=A_jm_j!/C$ and $F_0=1+\sum x_j$, we have
\[
 \log|x_j|=(\lambda_j+o(1))H,\quad
 h([1:x_1:\cdots:x_k])=H+o(H).
\]
The log sum of the primes where at least one $x_j$ is a nonunit
is bounded by $\vartheta(n)+\log|CA_1\cdots A_k|=o(H)$.
Suppose, after restriction,
that $\log\operatorname{rad}(F)\le(1-\eta)H$ with $\eta>0$.
As in Section~\ref{sec:four}, choose an irreducible variety
$Z\subset\mathbb G_m^k$ of least dimension containing infinitely
many of the points. Restrict to these points. The resulting
sequence is generic and $Z$ is geometrically irreducible over
$\mathbb Q$. Write $b=\dim Z\ge1$.

\smallskip
\noindent\textit{Step 1. Splitting off the torus directions.}
Take a smooth projective model $M$ dominating the closure in
$(\mathbb P^1)^k$, with reduced boundary $B$ above the coordinate
boundary having simple normal crossings. We may impose additional
resolutions below, retaining the entire reduced inverse image of
the coordinate boundary as $B$. Every ample height upstairs is
$O(H)$ on our generic sequence, by the rational inverse on a
dense open. Truncation at $B$ costs $o(H)$, so
\[
                     h_{K_M+B}\le o(H).
\]
All $b$-fold wedges of the $d\log x_j$ are sections of $K_M+B$
and some are nonzero by separability. Their ratios describe the
logarithmic tangent space of $Z$ in Pl\"ucker coordinates, giving
a rational map $\gamma$ to a Grassmannian. The linear system
argument of Section~\ref{sec:four} gives $h(\gamma)=o(H)$.

Let $W$ be the subgroup of $\mathbb Z^k$ consisting of integral
vectors contained in every logarithmic tangent space at smooth
points. It is saturated, since a linear space containing an integral
multiple $dv$ with $d\ne0$ also contains $v$. Each $v\in W$ generates a scaling
preserving $Z$. Indeed the derivation
$\sum v_i X_i\partial_i$ preserves the Laurent ideal of $Z$
because of tangency on the smooth locus. On the finite span of
the monomials of any one Laurent relation the derivation acts
diagonally. Interpolating its distinct eigenvalues extracts
each weight component as a relation. This proves invariance
under $X_i\mapsto t^{v_i} X_i$. Extending a basis of $W$ to an
integral basis yields, by a monomial change of variables,
\[
 Z=\mathbb G_m^r\times Y,\qquad x_j=T^{u_j}U_j(Q),
 \quad Q\in Y,\quad r=\operatorname{rank}W.
\]
Here the $U_j$ are characters of the ambient quotient torus
restricted to $Y$, and $T=(T_1,\ldots,T_r)$. Indeed the fibres
over the projection are whole tori, and the section $T=1$
identifies the image with a closed subvariety. All changes are
defined over $\mathbb Q$.

The logarithmic tangent map of $Y$ is generically finite onto
its image. Otherwise over $\mathbb C$ each point of a nonempty
open of the image has a positive-dimensional fibre meeting the
smooth locus. Choose a curve there on which some coordinate
varies. On its smooth completion a zero or pole of that coordinate
gives a nonzero integral vector of orders. This vector belongs to
the constant logarithmic tangent space along the curve because every
linear form annihilating that space gives a zero logarithmic
differential on the curve, hence has zero residue at the chosen
point. For a fixed nonzero integral vector the spaces containing
it form a closed set. A nonempty open of an irreducible complex
variety cannot be covered by countably many proper closed subsets
(for example, apply the Baire theorem on a smooth analytic open).
Thus one fixed vector belongs to all the spaces in the image.
Its lift with zero first $r$ coordinates contradicts the definition
of $W$.

The tangent map of $Y$ is obtained from $\gamma$ by discarding
the fixed first $r$ directions in the new coordinates. Its height
is $o(H)$. Generic finiteness gives $h(Q)=o(H)$ in the ambient
quotient torus. To see this on a dense open, each coordinate of
$Q$ satisfies a nonzero univariate equation with coefficients
rational in the image coordinates and nonzero leading term.
The elementary height bound for a polynomial root applies after
clearing denominators. It follows that $h(U_j(Q))=o(H)$ for
each $j$. The vector $\lambda=(\lambda_1,\ldots,\lambda_k)$
therefore lies in $W\otimes\mathbb R$ since all integral linear
forms annihilating $W$ have value $o(H)$ on $(\log|x_j|)_j$.
In particular $r\ge1$.

\smallskip
\noindent\textit{Step 2. A choice of direction and a prime.}
We prove that $F_0$ defines a reduced hypersurface on the torus
over the function field of $Y$. For $k=1$ this is immediate.
For $k\ge2$ choose a large fixed integer $L$ and integers
$e_1,\ldots,e_k$ with $e_k=L$ and
$\max_j|e_j-L\lambda_j|$ arbitrarily small. Such $L$ are
arbitrarily large by simultaneous approximation. Put the vectors
of fractional parts of multiples of $\lambda$ in small equal boxes
and subtract two in the same box. A bounded subsequence of positive
differences as box size tends to zero yields an exact period,
whose multiples suffice. The integral equations defining $W$
then hold exactly for $e=(e_j)$ by rounding their zero right
sides. Saturation gives $e\in W$, with $0<e_1<\cdots<e_k$.

For the chosen direction consider the specialization
\[
                  C+\sum_{j=1}^k A_j m_j! V^{e_j}.
\]
We construct a prime $p>L$ whose lower Newton polygon has just
two edges, each containing only its endpoints. In each case below
the admissible primes before exclusions lie in a fixed interval
$(cn,c'n)$ with $0<c<c'<1$. Its logarithmic prime weight is
$(c'-c+o(1))n$ by the prime number theorem, so we may require
$p\nmid A_1A_k$. We have $p^2>n$ eventually, so Legendre's formula gives
$v_p(m_j!)=\lfloor m_j/p\rfloor$. We first use
ordinates zero at the constant and $\lfloor m_j/p\rfloor$
at all positive abscissas.

If $\lambda_1\ge 1/2$, choose $[c,c']\subset(\lambda_1,\lambda_2)$.
The positive ordinates are $0,1,\ldots,1$, since $p>n/2$ and
$m_1<p<m_2$. Thus the lower edges have endpoints at abscissas
$0,e_1,L$. Each point strictly between $e_1$ and $L$ is above
the second edge.

For $\lambda_1<1/2$ choose a fixed $\delta>0$ so small that
$(1+\delta)\lambda_j<1$ for all $j<k$ and $\delta<1$.
Take the approximation error in $e$ smaller than half the
minimum distance of the $(1+\delta)\lambda_j$, $j<k$, to
$\{0,1\}$, and take $L$ large enough that $e_1<L/2$.
Choose $[c,c']$ with $[1/c',1/c]$ in a sufficiently small
neighborhood of $L-1-\delta>1$. The floors are then $e_j-1$
for $j<k$ and $L-2$ for $j=k$. These equalities persist for
all large $n$ since the limiting arguments of the floors stay
away from the integers. Subtract the abscissa from each ordinate.
This shear preserves lower faces. The resulting points are
$(0,0)$, $(e_j,-1)$ for $j<k$ and $(L,-2)$.
The inequality $e_1<L/2$ places the first positive point strictly
below the outer chord. All intervening points lie strictly above
the edge joining $(e_1,-1)$ to $(L,-2)$.

In both cases the true ordinates at $e_1,L$ are exact. The others
can only rise. Raising the constant ordinate by $v_p(C)$ decreases
the first slope and does not affect the second. Thus no restriction
on the prime support of $C$ or of intermediate coefficients is
needed. At a nonzero root exactly two terms attain the least
valuation, by the description of the lower edges. If the root
were repeated, applying $V(d/dV)-e_i$ for one of these two
exponents (with $e_0=0$) would give a vanishing sum with a single
term of least valuation, since $p>L$. This proves squarefreeness.
Dividing by $C$ gives the same conclusion for
$1+\sum x_j V^{e_j}$.

Consequently the scaling polynomial over the function field of
the variety $Z$ is squarefree, since a zero discriminant there would specialize
to zero everywhere on the torus. To pass to the asserted
hypersurface statement, view $F_0$ as a Laurent polynomial in
$T$ over $\mathbb Q(Y)$. The scaling $e$ is a cocharacter of
this torus. Any nonunit repeated factor with more than one
scaling weight would yield a repeated factor in the scaling
polynomial over $\mathbb Q(Z)$ after removing powers of $V$
from the univariate expression.
A factor with only one weight must divide the lowest-weight
component of $F_0$, which is $1$, hence is a unit in the Laurent
ring. This proves reducedness. The same argument works over an
algebraic closure in characteristic zero.

\smallskip
\noindent\textit{Step 3. Accounting for the boundary.}
Choose $M$ above to dominate also the closure in $\mathbb P^k$
via $[1:x_1:\cdots:x_k]$, and the projective closure of $Y$ in
the quotient coordinates. Resolve the combined boundary and the
pullback $D$ of the hyperplane $\sum_{i=0}^k X_i=0$ so that
$B'=B\cup D_{\rm red}$ has simple normal crossings. The symbol
$B$ still denotes exactly the reduced inverse image of the
coordinate boundary. Thus $h_D=H+o(H)$. We claim that
\[
                   h_{D-(B'-B)}=o(H).
\]
This effective divisor measures both overlap and excess multiplicity.
We check every prime component $E$ in its support.

If $E$ does not dominate $Y$, its height is $o(H)$. Indeed, choose a
hypersurface in the projective base containing the image of $E$
but not $Y$. Its pullback dominates $E$ and the height of the
pullback is $o(H)$. For a component dominating $Y$ whose general
point is outside $B$, the multiplicity must exceed one. Its image
in the smooth torus product over an open of $Y$ has codimension
at least two by Step 2. Indeed a birational morphism to a smooth
variety is an isomorphism at the generic point of a divisor there.
All $b$-fold wedges of the $d\log x_j$ then vanish along $E$,
since the restriction to $E$ has differential rank at most $b-2$.

It remains to consider $E\subset B$ dominating $Y$. Set
$w=(\operatorname{ord}_E T_\ell)_{\ell=1}^r$. This vector is
nonzero since all quotient characters are units at the generic
point and some $x_j$ has nonzero order. Include the constant term
by setting $u_0=0,U_0=1,x_0=1$. Let $J$ be the set minimizing
$\langle u_i,w\rangle$ and fix $j\in J$. In the projective chart
with pivot $x_j$, membership in $D$ means
\[
         \sum_{i\in J} \overline{T^{u_i-u_j}}\,
                         \overline{U_i/U_j}=0
              \quad\text{in the residue field at }E .
\]
The characters $u_i$ are distinct since their scaling weights
are distinct. This is therefore a nontrivial Laurent relation
over $\mathbb Q(Y)$ among residues of a basis of the rank
$r-1$ lattice $w^\perp\cap\mathbb Z^r$. If $r=1$ the relation
is impossible. Otherwise their relative transcendence degree is
at most $r-2$. In detail, take monomial coordinates for $T$
given by this basis and one additional character of nonzero
order, completing to an integral basis. Of their log differentials
only the last can have a pole. The others, together with the base
differentials, restrict on $E$ to rank at most
$r-2+\dim Y=b-2$. Thus every top logarithmic wedge has zero
residue at $E$, equivalently vanishes there as a section of
$K_M+B$. This last equivalence follows locally by writing a top
log form as a regular coefficient times $dz/z$ wedged with the
other coordinate differentials for a parameter $z$ cutting out $E$.

In both horizontal cases any nonzero top wedge has zero divisor
containing $E$. Its height gives $h_E\le h_{K_M+B}+O(1)\le o(H)$
on the generic sequence. In all these comparisons the heights
of fixed effective divisors are bounded below off their supports.
Summing with the fixed multiplicities proves the claim.

\smallskip
\noindent\textit{Step 4. Truncation at the new divisor.}
A nonzero logarithmic wedge also gives $h_{K_M+B}\ge-O(1)$.
Consequently $h_{K_M+B'}\ge H-o(H)$. Away from finitely many
places, reduction into $B'$ makes a coordinate a nonunit or,
when all coordinates and $C$ are units, makes $F$ divisible
by the prime. The costs of the first type and of primes of $C$
are $o(H)$. Applying truncated Vojta to $B'$ yields
$\log\operatorname{rad}(F)\ge H-o(H)$, a contradiction.
As before $\operatorname{rad}(F)^2\le |F|\prod_{v_p(F)=1}p$,
and removing primes at most $n$ costs $O(n)$. This proves the
theorem.
\end{proof}

\begin{corollary}[Arbitrary intermediate clusters]\label{fact:clusters}
Assume truncated Vojta through dimension $k$. Let $n$ be the
largest of distinct positive indices grouped into $k$ nonempty
sets $\mathcal C_i$ satisfying
\[
 \max_{s\in\mathcal C_i}|s/n-\lambda_i|\to0,\qquad
 0<\lambda_1<\cdots<\lambda_k=1 .
\]
If $k\ge2$, require diameter $o(n/\log n)$ for
$\mathcal C_1$ and $\mathcal C_k$ only. For any nonzero integer
$C$ with $\log |C|=o(H)$ and any signs one has
\[
 \log P_{>n}\left(C+\sum_{i=1}^k\sum_{s\in\mathcal C_i}
                    \varepsilon_s s!\right)\sim H,\qquad H=\log(n!).
\]
The cardinalities may grow. In particular, $C$ may be a nonempty
signed sum of distinct positive-index factorials of largest index
$o(n)$. When $k=1$ no extra diameter assumption is needed.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{fact:clusters}]
Put $m_i=\min \mathcal C_i$, $w_i=\max \mathcal C_i-m_i$ and
$A_i=\sum_{s\in\mathcal C_i}\varepsilon_s s!/m_i!$.
Each $A_i$ is a nonzero integer by factorial dominance, with
$|A_i|\le (w_i+1)n^{w_i}$. Since $w_i=o(n)$, all coefficients
have logarithmic size $o(H)$. For $k\ge2$ the two extreme ones
have logarithmic size $o(n)$, so their joint radical satisfies
Theorem~\ref{fact:scales}. Apply that theorem at $n'=m_k\sim n$.
Then $\log(n'!)\sim H$ and deleting primes in $(n',n]$ costs
$O(n)$. Finally a signed lower sum of largest index $a=o(n)$
is nonzero and bounded by $2a!$, with logarithm $o(H)$.
\end{proof}

\begin{remark}
For instance, a prime shift $e^n<C<2e^n$ satisfies the size
hypothesis although $\log\operatorname{rad}(C)>n$. Four distinct
positive limiting scales with one term at each extreme and any
such shift give the full equivalent in dimension four.
When either extreme is wider, the prime selection may fail.
The next theorem gives a lower bound in that setting.
\end{remark}

\section{Colliding scales and arbitrary spacings}\label{sec:collide}

We first give the more general version with a growing number
of summands. Here the almost-all short-interval theorem
of Guth and Maynard~\cite[Corollary~1.4]{GM} allows more terms
than a pointwise interval estimate.

\begin{theorem}[A positive proportion at colliding scales]\label{fact:collision}
Fix $k\ge1$, $0<\eta<13/28$ and real numbers
$0=\lambda_0<\lambda_1<\dots<\lambda_k=1$.
Assume truncated Vojta through dimension $k$ as in
Section~\ref{sec:four}. For $n\to\infty$ suppose that the indices
of a signed sum $F$ of distinct positive-index factorials, largest
index $n$, partition into nonempty groups
$\mathcal C_0,\ldots,\mathcal C_k$ with
\[
 \max_{m\in\mathcal C_i}|m/n-\lambda_i|\longrightarrow0,\qquad
 \sum_{i=0}^k|\mathcal C_i|\le (13/28-\eta)\frac{\log n}{\log\log n} .
\]
Then
\[
       \liminf\frac{\log P_{>n}(F)}{\log(n!)}\ge\lambda_1.
\]
\end{theorem}

Write $a_i=\min\mathcal C_i$, $\beta_i=a_i/n$ and
$B_i=\sum_{m\in\mathcal C_i}\varepsilon_m m!$, with
$\varepsilon_m\in\{1,-1\}$. Each nonempty partial sum within a
group is nonzero by dominance of the largest factorial. We have
$\log|B_i|=(\lambda_i+o(1))H$ with $H=\log(n!)$. Indeed the sum
of all smaller positive-index factorials below $m!$ is at most
$2(m-1)!$ for $m\ge2$, and Stirling applies at every positive
scale. Also $\log\operatorname{rad}(B_i)=o(H)$ since $B_i/a_i!$
is integral of log size $o(H)$, and $\log\operatorname{rad}(a_i!)=O(n)$.

\subsection{Finding a simple first edge}

\begin{lemma}[A simple first edge]\label{fact:firstedge}
For any fixed integers $0=e_0<e_1<\cdots<e_k$, for all sufficiently
large $n$ in the theorem there exists a prime $p>e_k$ such that
the first lower edge of the points
$(e_i,v_p(B_i))$, $0\le i\le k$, contains just its two endpoints.
In particular $\sum_i B_i V^{e_i}$ has at least $e_1$ simple
roots over $\overline{\mathbb Q}$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{fact:firstedge}]
We select primes on a scale $X$ for which long factorial ratios
vanish modulo $p$, short prefixes have logarithmic size $o(X)$,
and the slopes out of the left endpoint are pairwise distinct.

\smallskip\noindent
\emph{Selecting a range.}
Form a list of nonnegative numbers consisting of all consecutive
gaps within groups divided by $n$, the number $\beta_0$, and
\[
 d_{ij}=\left|e_j(\beta_i-\beta_0)-e_i(\beta_j-\beta_0)\right|
                         \qquad(1\le i<j\le k).
\]
Its length $b$ is at most $(13/28-\eta)L/\log L+O_k(1)$ with
$L=\log n$. Choose $\tau>0$ so small that
\[
          a=(1+3\tau)(13/28-\eta/2)<13/28.
\]
Consider $T_j=L^{2+(1+3\tau)j}$ for
$0\le j\le \lfloor(13/28-\eta/2)L/\log L\rfloor$.
The intervals
\[
            \left(\frac{1}{T_j L^{1+\tau}},\
                         \frac{L^\tau}{T_j}\right)
\]
are pairwise disjoint. At least $\gg_\eta L/\log L$ indices are
available for which no list entry lies in the corresponding
interval. Moreover, each entry $g$ contributes at most
$2L^{-\tau}$ to
\[
       \sum_j L T_j
          \sum_{g\ {\rm on\ the\ list}:\ g\le1/(T_j L^{1+\tau})} g .
\]
Indeed the nonzero contributions for a given entry form a
geometric progression ending at most at $L^{-\tau}$.
Averaging over available choices therefore provides $T=T_j$
such that
\[
 L^2\le T\le n^{a+o(1)},\qquad
 LT\sum_{g\ {\rm small}}g=o(1),
\]
where every entry is either small, at most $1/(T L^{1+\tau})$,
or large, at least $L^\tau/T$. The sum includes multiplicities.
This control of the total small gaps will allow a long prefix.

\smallskip\noindent
\emph{Controlling the floors.}
We construct $\gg T$ disjoint intervals of fixed positive
length at height $\asymp T$, on each of which
\[
  \lfloor t\beta_i\rfloor-\lfloor t\beta_0\rfloor=r_i-1
                           \quad(1\le i\le k)
\]
with integers $r_i$ close to $q(\beta_i-\beta_0)$ for a common
integer $q\asymp T$ depending on the interval.
Choose a fixed small $\xi>0$ with
$10\xi<\lambda_1/8$ and $10 e_k\xi<1$.
Partition the unit $k$-cube into a fixed number $D$ of boxes of
side at most $\xi$. Color the integers $1\le u\le T$ by the box
containing $(\{u(\beta_i-\beta_0)\})_{i=1}^k$.
If $\beta_0$ is small, subtract the least member of a most
frequent color from each member in its upper half in sorted order.
This gives $\gg T$ distinct differences $q\gg T$ and
$0\le q\beta_0\le L^{-1-\tau}$.

If $\beta_0$ is large we need the fractional part at zero to
approach a small interval from the right side. Put $J=D+1$ and
for $j=0,\ldots,J-1$ consider all integers $u_j$ with
\[
 \frac{u_j}{T}\in\left(\frac jJ,\frac{j+1/3}J\right),
 \qquad
 \{u_j\beta_0\}\in
      \left(\frac{(j+1/3)\xi}J,\frac{(j+2/3)\xi}J\right).
\]
There are $\gg T$ choices in each box since $T\beta_0\ge L^\tau$
and $\beta_0=o(1)$. Indeed the unwrapped values traverse
$\gg T\beta_0$ complete unit intervals, with $\gg1/\beta_0$
hits in each. Choose a most frequent color in each box. Two
boxes have the same chosen color. Fix one integer of that color
in the earlier box and subtract it from all choices of that
color in the later box. This again gives $\gg T$ distinct $q\gg T$,
now with $2\xi/(3J)\le\{q\beta_0\}<\xi$. Constants here and below
may depend on the fixed scales and exponents.

For each such difference there are integers $r_i$ such that
$|q(\beta_i-\beta_0)-r_i|\le\xi$.
For $t=q-\delta$, $1/4\le\delta\le1/3$, subtracting
$\delta\beta_0$ leaves $\lfloor t\beta_0\rfloor=\lfloor q\beta_0\rfloor$
for all large $n$ by the two alternatives above. In the small case
this simply says $0\le t\beta_0<1$.
Moreover
\[
 t\beta_i-\lfloor q\beta_0\rfloor-r_i
 =\{q\beta_0\}+q(\beta_i-\beta_0)-r_i-\delta\beta_i\in(-1,0)
\]
since $\beta_i\ge\lambda_1/2$ eventually. This proves the
desired floor pattern. For $i<j$ with $i\ge1$,
$|e_jr_i-e_ir_j|$ differs from $q d_{ij}$ by at most
$2e_k\xi$. If $d_{ij}$ is small then $e_jr_i-e_ir_j=0$ by
integrality, and if it is large its absolute value tends to
infinity uniformly. In either case, for large $n$,
\begin{equation}\label{fact:distinct}
          e_j(r_i-1)-e_i(r_j-1)\ne0.
\end{equation}

\smallskip\noindent
\emph{Realizing the floors by valuations.}
Put $X=n/T$. The union of the intervals
$q-1/3\le n/p\le q-1/4$ has $\gg T$ disjoint components,
all at scale $X$ and of lengths $\asymp X/T$. We claim that the
primes in the union have total log weight $\gg X$. Indeed
\[
       X/T\ \ge\ X^{(1-2a)/(1-a)-o(1)},\qquad
                         (1-2a)/(1-a)>2/15.
\]
Choose $2/15<\theta<\min(0.99,(1-2a)/(1-a))$ and let
$y=\lfloor X^\theta\rfloor$. There are $\gg X$ integer starting
points $x$ with $(x,x+y]$ contained in a component, since
$y=o(X/T)$. By~\cite[Corollary~1.4]{GM}, applied on a bounded
number of dyadic intervals at scale $X$ with an exponent loss
smaller than $\theta-2/15$, all but $o(X)$ such starts give
$\gg y/\log X$ primes. Summing their logarithms and observing
that any prime occurs for at most $y+1$ starts proves the claim.
Every such prime satisfies $p^2>n$ and $p>e_k$ eventually.

In each group take the prefix ending just before its first large
gap, or the whole group if there is none. Divide this signed
partial sum by $a_i!$ to obtain a nonzero integer $D_i$. The
width of the prefix is at most $n\sum_{g\ {\rm small}}g=o(X/L)$.
Thus $\log|D_i|\le\log n+o(X/L)\log n=o(X)$.
Choose an available prime missing every $D_i$. All later terms
after the prefix vanish modulo $p$ after division by $a_i!$,
because they follow a gap of length at least $nL^\tau/T>p$.
It follows that
\[
             v_p(B_i)=v_p(a_i!)=\lfloor a_i/p\rfloor.
\]
By \eqref{fact:distinct} the slopes from the zeroth point to all
the others are pairwise distinct. The least slope gives the
claimed edge.

If its other endpoint is at $e_j$, the Newton polygon theorem
counts $e_j$ roots with valuation the negative of that slope.
Equivalently, after rescaling the variable over a finite extension
of $\mathbb Q_p$ to that valuation and dividing by $B_0$, the
integral polynomial reduces to $1+cV^{e_j}$ with $c\ne0$.
This binomial has $e_j$ distinct nonzero roots over the algebraic
closure of the residue field, since $p>e_k$. Hensel lifting after
an unramified extension proves that at least $e_j\ge e_1$ roots
are simple. Simplicity and the count persist over the algebraic
closure of $\mathbb Q$ by factorization in characteristic zero.
\end{proof}

\subsection{The weight of the simple factors}

\begin{proof}[Proof of Theorem~\ref{fact:collision}]
Suppose a subsequence violates the lower bound by a fixed
positive amount. Set $x_i=B_i/B_0$ for $i=1,\ldots,k$ and
$F_0=1+\sum_i x_i$. The log height of $[1:x_1:\cdots:x_k]$ is
$H+o(H)$, and the prime support of all the $x_i$ together has
log weight $o(H)$. Choose a generic sequence on a minimal
variety $Z$ as in Section~\ref{sec:scales}. Step 1 there
applies with this support bound. Thus $Z=\mathbb G_m^r\times Y$ in monomial coordinates,
$h(Q)=o(H)$ for the projection $Q$ to $Y$, and the scaling
lattice $W$ contains $\lambda=(\lambda_1,\ldots,\lambda_k)$
in its real span. Write $T$ for the torus coordinates in this
proof, independently of the range parameter in the lemma.
The logarithms of their absolute values divided by $H$ tend to a
vector $\ell$ in $\mathbb R^r$ by the integral change of coordinates.
The character $T^{u_i}$ in $x_i=T^{u_i}U_i(Q)$ has weight
$\langle u_i,\ell\rangle=\lambda_i$.

Over $\mathbb Q(Y)$ factor the Laurent polynomial $F_0$ as
\[
                         F_0=\prod_{\nu}G_\nu^{m_\nu}
\]
with distinct nonunit irreducibles. The least and greatest weight
terms of $F_0$ are unique. The corresponding initial forms of
a product multiply, and a Laurent product is a monomial only if
each factor is a monomial. Thus every factor has unique extremes.
Divide each by its least term, which leaves the displayed equality
unchanged since the least term of $F_0$ is $1$. Now the least
term of each $G_\nu$ is $1$ and its greatest weight $w_\nu$
is strictly positive. We have $\sum_\nu m_\nu w_\nu=1$.

We claim that
\begin{equation}\label{fact:width}
                   \sum_{m_\nu=1}w_\nu\ge\lambda_1 .
\end{equation}
Take integral cocharacters $e\in W$ with $e/L'\to\lambda$
as $L'\to\infty$, for example by rounding coordinates in a
basis of $W$. For each sufficiently large fixed choice,
$0<e_1<\dots<e_k$ and all factor extremes remain unchanged
under this weighting. Let $d_\nu(e)$ be the resulting largest
weight in $G_\nu$, so $d_\nu(e)/L'\to w_\nu$. Scale along $e$
with variable $V$, and specialize at a point of the generic
sequence where all coefficients are defined and nonzero. Then
$F_0$ becomes $\sum_{i=0}^k B_i V^{e_i}/B_0$ and each $G_\nu$
becomes an ordinary polynomial with constant term $1$ and
degree $d_\nu(e)$. By Lemma~\ref{fact:firstedge}, for this fixed
$e$ and sufficiently large $n$ there are at least $e_1$ simple
roots. These can come only from factors with $m_\nu=1$.
Hence $\sum_{m_\nu=1}d_\nu(e)\ge e_1$. This is a statement about
the fixed factorization, so dividing by $L'$ and passing to the
limit gives \eqref{fact:width} without uniformity in $e$.

\smallskip\noindent
\emph{Counting the distinct factors together.}
Set $G=\prod_\nu G_\nu$ and $w=\sum_\nu w_\nu$. Coefficients in
$\mathbb Q(Y)^\times$ evaluated at $Q$ have height $o(H)$ by the
height bound for rational functions on a dense open. The unique
greatest term of each factor therefore gives
\[
          \log |G_\nu(T,Q)|=(w_\nu+o(1))H .
\]
There is also a simultaneous denominator bound. For each finite
prime, the least coefficient valuation of Laurent polynomials
in auxiliary variables $Z'$ is additive under multiplication,
by reduction modulo the prime after rescaling. Apply this to the
factorization with $T$ replaced by $TZ'$ coordinatewise, keeping
the point $(T,Q)$ fixed. Each normalized factor has coefficient
$1$, so its minimum is nonpositive. The product has minimum at
least $-v_p(B_0)$ since the monomials $1,T^{u_i}$ are distinct.
Evaluating at $Z'=1$ cannot decrease any minimum. The sum of the
log denominators of the factor values is thus at most
$\log|B_0|=o(H)$. In particular the sum of their log numerators
is $wH+o(H)$.

Choose a smooth projective model $M$ as in Step 3 of
Section~\ref{sec:scales}, now resolving also the map
$G:M\to\mathbb P^1$. Write $D=G^*(0)$ and
$B'=B\cup D_{\rm red}$ with simple normal crossings. We verify
the comparison
\[
          h_{K_M+B'}\ge wH-o(H).
\]
Indeed $h_D=h(G)+O(1)\ge\log |G|+O(1)=wH+o(H)$.
As in Step 3, vertical components over the base have height
$o(H)$. Off $B$, any horizontal component of multiplicity
greater than one maps to codimension at least two in the smooth
torus product over a dense open of $Y$ because $G$ is squarefree.
The top logarithmic wedges vanish there. For a horizontal
component in $B$ with order vector $v$ on $T$, all nonzero
coefficients of $G$ are units at its generic point. Its minimum
character order is at most zero by the constant term. For $G$
to have a zero, the terms of that minimum order must cancel
in the residue field, after dividing by one of them. The resulting
relation among distinct characters in $v^\perp$ is nontrivial
over $\mathbb Q(Y)$. The residue argument of Step 3 therefore
applies to these wedges as well. This accounts for every component
of $D-(B'-B)$, including exceptional divisors. The bound
$-O(1)\le h_{K_M+B}\le o(H)$ used there still follows from the
coordinate support and a nonzero wedge.

Away from finitely many places, reduction into $B'$ requires
a coordinate nonunit or reduction of $G$ to zero. Truncated
Vojta now gives
\[
       \sum_{p:\ v_p(G)>0}\log p\ge wH-o(H).
\]
The difference between the sum of the log numerators above and
this last prime sum is nonnegative term by term and is $o(H)$.
At primes not dividing any denominator, if the total numerator
order is $a\ge2$, its contribution $a\log p$ costs at most twice
the difference $(a-1)\log p$. The primes of the denominators or
of $B_0$ have total log weight $o(H)$, so on them too the total
numerator contribution is $o(H)$ by the same difference bound
plus one copy of each prime. Primes at most $n$ cost $O(n)$ for
one copy each. Consequently, up to $o(H)$, all the numerator
weight of factors with $m_\nu=1$ lies at primes above $n$ with
exactly one numerator order in all factors together and no
denominator or $B_0$ contribution. Each occurs exactly once in
$F=B_0\prod_\nu G_\nu^{m_\nu}$. Equation~\eqref{fact:width}
contradicts the assumed deficit and finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fact:any}]
For the liminf assertion, if the ratio tended to zero along a
subsequence, pass further to a fixed number of terms and limits
of every $n_i/n$. The distinct positive limits form the positive
scales of Theorem~\ref{fact:collision}, and zero occurs because
$n_0=o(n)$. The number of positive scales is at most $k$.
Taking $\eta=1/4$ gives a strictly positive lower bound, a
contradiction. For finiteness, an infinite family with powerful
absolute values has a subsequence with largest index tending
to infinity. If the least index stays bounded on a subsequence,
use the liminf assertion. Otherwise it tends to infinity, and
Theorem~\ref{fact:digits} at order one applies to the at most
$k+1$ terms in the first block. Nonvanishing of every prefix
follows from factorial dominance. The arbitrary tail in that
theorem includes all remaining terms.
\end{proof}

\section{Polynomial images in a window of factorial digits}\label{e2:head}
Fix a finite alphabet $\mathcal D\subset\mathbb Z$ with
$D=|\mathcal D|\ge2$. Prescribe any integer $C$ and a window
$1\le L\le U\le N$. Set $b_j=j!/L!$ for $L\le j\le U$.
All constants in the following theorem are uniform in $C,L,U$
and the coefficients of the polynomial.

\begin{theorem}[Uniform polynomial-image bound]\label{e2:polys}
For $N\ge3$ and every integer polynomial $P$ of degree $d\ge2$,
the number of words $(a_L,\ldots,a_U)\in\mathcal D^{U-L+1}$
such that
\[
                     C+\sum_{j=L}^{U}a_j j!\ \in P(\mathbb Z)
\]
is at most
\[
 D^{(U-L)/d}\exp\!\left(O_{\mathcal D}
       \left(\frac{N\log(2d)}{\log N}\right)\right).
\]
The same bound holds with $j!$ replaced by $b_j$. The digits
outside the window may therefore be fixed arbitrarily. There is no
dependence on the height of the prescribed translation.

More precisely, for either system let just the digits in
$J\subseteq[L,U]\cap\mathbb Z$ vary. For a constant $c>0$ depending
only on $\mathcal D$, put
\[
 w(J)=\max\left\{\#(J\cap[r,m]):L\le r\le m\le U,\
                 m-r\le\frac{U-L}{d}+\frac{cN}{\log N}\right\}.
\]
The bound holds with $D^{w(J)}$ in place of $D^{(U-L)/d}$.
\end{theorem}

In the next three lemmas we extend $v=v_p$ to
$\overline{\mathbb Q}_p$ with $v(p)=1$ and $v(0)=+\infty$.
All polynomials below have integer coefficients.

\begin{lemma}[Coefficient divisibility on preimages]\label{e2:pre}
For an integer polynomial $Q$ of degree $d\ge1$ and $e\ge1$, the set of integers
satisfying $Q(z)\equiv0\bmod p^e$ is covered by at most $d$
residue classes modulo possibly different powers of $p$.
On each class $z=c+p^s t$ every coefficient of $Q(c+p^s T)$
is divisible by $p^e$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{e2:pre}]
Assign each solution $z$ to a
closest root $\alpha$ of $Q$, maximizing $v(z-\alpha)$. For each
nonempty group choose a representative $c$ for which this maximum
is minimal. Such a minimum exists since the valuation group of
a finite splitting field is discrete and each distance valuation to a root $\alpha$ is bounded below
by $\min(0,v(\alpha))$.
In the case of an infinite minimum the group is a singleton root
and one may use $s=e$ by direct expansion at this root.
Otherwise put $s=\lceil v(c-\alpha)\rceil$.
The maximum is nonnegative if a root is integral. When the maximum
is negative replace $s$ by zero. All integer solutions in this group
belong to the class since $v(z-c)\ge v(c-\alpha)$ by minimality
and the ultrametric inequality. In the factorization of $Q(c+p^sT)$, every
linear factor has both coefficients of valuation at least that of
its constant coefficient. The leading scalar and the product of
these constant coefficients give $Q(c)$, proving the assertion.
\end{proof}

\begin{lemma}[Critical images]\label{e2:crit}
Let $\deg P=d\ge2$.
If $p^r\mid P'(z)$ with $r\ge1$, the possible values of $P(z)$
modulo $p^r$ occupy at most $(d-1)p^{\lfloor\log_p d\rfloor}$
classes. For $g\mid U!$ the values $P(z)\bmod g$ with
$g\mid P'(z)$ occupy at most $d^{2\pi(U)}$ classes.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{e2:crit}]
Assign $z$ to a closest root $\alpha$ of $P'$. For $z,z'$
in the same group, order the pair so that
$v(z-\alpha)\le v(z'-\alpha)$. If both are infinite then
$z=z'$. Otherwise $v(z'-z)\ge\max(0,v(z-\alpha))$, so each
coefficient of $P'(z+(z'-z)T)$ has valuation at least
$v(P'(z))$ by expansion in linear factors. Polynomial integration
in characteristic zero gives
\[
 P(z')-P(z)=(z'-z)\int_0^1 P'(z+(z'-z)T)\,dT .
\]
The only divisors introduced are integers between $1$ and $d$.
Thus the difference has valuation at least $r-\lfloor\log_p d\rfloor$.
Within a group at most $p^{\lfloor\log_p d\rfloor}$ residues
are possible modulo $p^r$, including the case of a nonpositive
lower bound on the valuation. There are at most $d-1$ groups.
Multiply the resulting estimates over $p\mid g$ by the Chinese
remainder theorem, using $p^{\lfloor\log_p d\rfloor}\le d$.
\end{proof}

\begin{lemma}[Fibres with prescribed derivative order]\label{e2:inv}
Let $\deg P=d\ge2$ and $A\in\mathbb Z$.
Suppose $P(z)\equiv A\bmod p^e$ and $\min(e,v(P'(z)))=r$.
For fixed $r$ the integers $z$ occupy at most $d$ classes modulo $p^{e-r}$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{e2:inv}]
For $r<e$, assign $z$ to a closest root of $P-A$. If $P(z)\ne A$,
the logarithmic derivative gives
$v(P'(z))\ge v(P(z)-A)-\max_\alpha v(z-\alpha)$.
Thus the closest root has distance of valuation at least $e-r$,
also true for an exact root. All integers assigned to the same root
are congruent modulo $p^{e-r}$. The case $r=e$ is automatic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{e2:polys}]
For the normalized weights subtract $C$ from $P$. For the original
weights apply Lemma~\ref{e2:pre} to $P-C$ at each prime power exactly
dividing $L!$. Intersect the chosen classes by the Chinese remainder
theorem to write $z=c+qt$ in each of at most $d^{\pi(L)}$ classes.
On each class all coefficients of $(P(c+qT)-C)/L!$ are integral,
since the substitution refines each local substitution by an
integral affine change. Its degree is still $d$. It suffices to
count words for the normalized problem, denoting the new polynomial
again by $P$.

Write
$Y=\sum_{j=L}^{U}a_j b_j=P(z)$ and $X=b_U$. We may keep prescribed
digits in this equality. As $b_{j+1}/b_j=j+1\ge2$,
$|Y|\le c_{\mathcal D}X$ with $c_{\mathcal D}\ge1$.
The integers $z$ lie in at most $d$ real intervals of length
$2(c_{\mathcal D}X)^{1/d}$, since some complex root of $P$ is
within $(c_{\mathcal D}X)^{1/d}$ of $z$. Here the leading coefficient
is a nonzero integer. This step is uniform even near critical values.

For $L\le j\le U$ set $g_j=\gcd(P'(z),b_j)$,
$q_j=b_j/g_j$, allowing $\gcd(0,b_j)=b_j$.
Select the first $m$ with $q_m\ge X^{1/d}$, or put $m=U$ if
there is none. Since $q_{j+1}/q_j$ divides $j+1$, one has
$q_m\le NX^{1/d}$. Fix $m$ and $g=g_m$.
There are at most $N\tau(U!)$ such choices. The elementary estimates
\[
 \pi(N)\ll N/\log N,\qquad
 \log\tau(N!)\ll N/\log N
\]
suffice. For the latter, primes up to $\sqrt N$ cost
$O(\sqrt N\log N)$ and the dyadic ranges
$N/2^{i+1}<p\le N/2^i$ above $\sqrt N$ cost
$O((i+1)N/(2^i\log N))$ by the prime counting bound.

By Lemma~\ref{e2:crit} the residue $Y\bmod g$ has
at most $d^{2\pi(U)}$ choices. Let $r$ be maximal with
$L\le r\le m$ and $b_r\le g$. Once the digits from $r$ through
$m-1$ are given, the digits below $r$ have only $O_{\mathcal D}(1)$
possibilities. Indeed their total has absolute value at most
$c_{\mathcal D}g$, and its residue modulo $g$ is fixed.
Each integer total has boundedly many representations, since above
a fixed index depending on $\mathcal D$ the largest differing
digit outweighs all lower differences. Explicitly, if the last
difference is at $j$, its absolute contribution is at least $b_j$,
whereas all earlier differences total at most
$2\operatorname{diam}(\mathcal D)b_j/j$ in absolute value. The digits at $m$ and
above disappear modulo $g$.

The same prefix determines $Y\bmod b_m$. When the threshold
is attained Lemma~\ref{e2:inv} applied prime by prime gives at most
$d^{\pi(U)}$ classes of $z$ modulo $q_m$, since each $p^e$
exactly dividing $b_m$ contributes exponent $e-v_p(g)$ to $q_m$.
The real intervals
then leave $O_{\mathcal D}(d)$ integers per class, each giving
only $O_{\mathcal D}(1)$ words. If no threshold is attained,
$m=U$ and there is just one last digit to prescribe.
Finally $g/b_r\le N$ and hence
\[
 \log(b_m/b_r)\le \tfrac1d\log X+2\log N.
\]
Uniformly for $1\le a\le b\le N$ one has
$\log(b!/a!)=(b-a)\log N+O(N)$, by summing
$\log(N/j)$ up to $N$. Thus $m-r\le (U-L)/d+cN/\log N$ for a fixed $c$. Prescribing
$r,\ldots,m-1$ uses at most $D^{w(J)}$ choices, or directly
$D^{(U-L)/d}\exp(O_{\mathcal D}(N/\log N))$. All remaining factors,
including $d^{\pi(L)}N\tau(U!)d^{3\pi(U)}O_{\mathcal D}(d)$,
are absorbed by the displayed exponential error.
\end{proof}

\begin{corollary}[Rational polynomial images]\label{e2:rational}
Let $P\in\mathbb Q[X]$ have degree $d\ge2$, let $C\in\mathbb Q$
and let $q\ge1$ be any integer with $R=q(P-C)\in\mathbb Z[X]$.
Both estimates in Theorem~\ref{e2:polys} hold with an extra
factor $d^{\omega(q)}$, where $\omega$ counts distinct prime factors.
For fixed $d$ and $\omega(q)=o(N)$ the first bound is still
$D^{(U-L)/d+o(N)}$. In particular, that exponent holds uniformly
for integer-valued polynomials of fixed degree with integral shifts.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{e2:rational}]
Take $a=L!$ for the original weights and $a=1$ for normalized
weights. A solution satisfies
\[
                 R(z)=qa\sum_{j=L}^U a_j b_j .
\]
By Lemma~\ref{e2:pre} and the Chinese remainder theorem, the
solutions of $R(z)\equiv0\bmod qa$ lie in at most
$d^{\omega(qa)}\le d^{\omega(q)+\pi(L)}$ classes on each of which
$R(z)/(qa)$ becomes an integral polynomial in the new parameter.
The normalized estimate applies on each class. Its error absorbs
$d^{\pi(L)}$. For the last assertion, if $P(\mathbb Z)\subseteq
\mathbb Z$, the forward difference $\Delta P(X)=P(X+1)-P(X)$
gives the interpolation identity
\[
                  P(X)=\sum_{j=0}^d (\Delta^jP)(0)\binom Xj .
\]
Indeed $\Delta\binom Xj=\binom X{j-1}$ for $j\ge1$, so the two
polynomials have identical successive differences at zero through
order $d$. All coefficients in this basis are integers. Hence
$q=d!$ suffices when $C$ is integral.
\end{proof}

\begin{corollary}[All exponents above a fixed cutoff]\label{e2:allpowers}
Fix an integer $k\ge2$. For $\log(2+|C|)=O(N\log N)$, among all words of
length $N$ at most $D^{N/k+o(N)}$ give
$C+\sum_{j=1}^{N}a_jj!=z^d$ with integers $z$ and $d\ge k$.
The same bound holds in any window, with exponent
$(U-L)/k+o(N)$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{e2:allpowers}]
For $d\le(\log N)^2$ sum Theorem~\ref{e2:polys}. For larger exponents, $|z|^d\le\exp(O(N\log N))$ implies
$|z|\le\exp(O(N/\log N))$. Except for $z=0,\pm1$ only
$O(N\log N)$ exponents are possible. The bounded multiplicity
of each integer total gives the assertion.
\end{proof}

\begin{remark}
For a fixed $d$ the polynomial theorem applies to infinitely
many translations separately with identical constants. In
particular, if $U-L\ge\eta N$ with fixed $\eta>0$, the fraction
of successful completions of \emph{any} prescribed exterior digits
is at most $D^{-(1-1/d)(U-L)+o(N)}$. These are upper bounds on
counts, and do not imply finiteness in Erd\H os problem 1108.
\end{remark}

\section{Consequences for sums of distinct factorials}
\begin{corollary}[Restrictions on the largest indices]
\label{fact:consequences}
Let $F$ be a signed sum of distinct positive-index factorials with
largest index $n\to\infty$ and put $H=\log(n!)$.
\begin{enumerate}
\item Under $\mathsf V_{2,1}$, if there are at least three terms
and the third largest index is at most $(1/2-\epsilon)n$ for
fixed $0<\epsilon<1/2$, then $\log P_{>n}(F)\ge(2\epsilon-o(1))H$.
\item Under the assumption of Theorem~\ref{four:signed}, if there
are at least four terms and the fourth largest index is
$o(n/\log n)$, then $\log P_{>n}(F)\sim H$.
\end{enumerate}
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{fact:consequences}]
Any nonempty signed lower sum $C$ of largest index $a$ satisfies
$1\le|C|\le2a!$ by dominance. Replacing that sum by $C$ preserves
nonvanishing of every nonempty subsum. In the first case take $a$
to be the third largest index. Then
$\log|C|\le (1/2-\epsilon+o(1))H$ by Stirling's formula.
Apply Theorem~\ref{fact:main} with $|A|=|B|=1$. In the second
case take $a$ to be the fourth largest index. Then
$\log\operatorname{rad}(C)\le\log |C|\le\log 2+a\log a=o(n)$.
Corollary~\ref{four:moving} applies.
\end{proof}

\section{Perfect powers among distinct factorial sums through index 86}
\label{h:sec}
The values in this section are known. OEIS entries
A014597 and A025494~\cite{OEISroots,OEISsquares} list roots
and squares, respectively. A051760~\cite{OEIShigher} lists
higher powers and A051761~\cite{OEISall} includes the extra unit
$0!$ and the empty sum. The shifted-square variant is
A363212~\cite{OEISshift}. We give the tested range and the
integer arithmetic needed to verify its completeness.

\begin{theorem}[Finite computation]\label{h:main}
Among nonempty sums of distinct members of $1!,\ldots,86!$ there
are exactly nineteen distinct values of the form $y^k$, $y\ge1$,
$k\ge2$ integers. Fifteen are the squares of
\[
 1,3,5,11,12,27,29,71,72,213,215,603,635,1917,1183893
\]
and the other four are $8,27,32,128$. If $0!$ and $1!$ are both
available as different indices, the only extra value is $4$.
No representation of a perfect power in the tested range has
largest index exceeding $15$.
\end{theorem}

\subsection{An exhaustive interval decomposition}
Let $F_j=j!$, $L_j=\sum_{i=0}^jF_i$.
\begin{lemma}[Exact interval search]\label{h:interval}
For $n\ge3$ and any prime $k$ with $2^k\le L_n$, put
$t=\lfloor F_n^{1/k}\rfloor$ and let $m$ be the largest integer
$2\le m<n$ for which $L_m<(t+1)^k-t^k$.
For each sum $A$ from indices $m+1,\dots,n$ containing $F_n$,
there is at most one candidate $k$th power, namely
$(\lfloor(A-1)^{1/k}\rfloor+1)^k$. Greedy subtraction decides
whether its difference from $A$ is representable at indices at
most $m$. Through index $N$ the full search takes at most
$2^{N/2+o(N)}$ bit operations.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{h:interval}]
Digits at $0,1,2$ are represented by a residual value in $[0,4]$,
or $[0,3]$ for positive indices. The inequality $L_{j-1}<F_j$ holds at $j=3$ and
is preserved since $L_j<2F_j<F_{j+1}$. Thus every representable
residual at level $j\ge3$ uses $F_j$ exactly when it is at least
$F_j$. This proves the greedy criterion by descending induction.
The cases $y=1$ and sums at most 4 are immediate.
For $y>1$ some prime divisor of the exponent suffices, and
$2^k\le L_N$ bounds the prime exponents to test.

Fix the highest index $n\ge3$. Skip a prime exponent $k$ if
$2^k>L_n$. Put $t=\lfloor F_n^{1/k}\rfloor$ and take the largest
$2\le m<n$ with $L_m<(t+1)^k-t^k$. Such an $m$ exists since at
$n=3$, $k=2$ the gap is 5, and for $k\ge3$ it is at least 7.
For each possible sum $A$ of digits above $m$ including $F_n$,
the interval $[A,A+L_m]$ contains at most one $k$th power,
since $A\ge F_n$ and consecutive power gaps increase.
Compute $\lceil A^{1/k}\rceil$ in integer arithmetic and check the
residual exactly. For the bit-mask traversal, incrementing a mask to $i>0$ sets
bit $r=v_2(i)$ and clears the $r$ preceding bits. Hence the
prefix sum changes by $F_{m+1+r}-L_{m+r}+L_m$. This gives the
update in \path{higher.cpp}.
For fixed $k$, Stirling's formula gives $m=(1-1/k+o(1))n$.
Uniformly in $k$ the gap is at least $F_n^{1-1/k}$, since it is at
least $(t+1)^{k-1}$. In particular the gap is at least
$\sqrt{F_n}$. If $m<n-1$ then $2F_{m+1}\ge L_{m+1}\ge\sqrt{F_n}$,
so $m\ge n/2-O(n/\log n)$ by Stirling, uniformly in $k$.
There are $2^{n-m-1}$ prefixes, $O(N\log N)$ exponents, and all
integer operations, including root extraction by bisection, have
polynomial bit cost in $N$. Thus the direct algorithm for all powers through
index $N$ takes at most $2^{N/2+o(N)}$ bit operations, including
the polynomial number of exponents and arithmetic overhead.
\end{proof}

\subsection{A square sieve using integer arithmetic}
For $30\le n\le86$, put $S=2^{28}$ and $M=12!$.
Choose the largest $m,h<n$ satisfying respectively
\[
 S L_m\le2(S-64)\lfloor\sqrt{F_n}\rfloor,\qquad
 4096 L_h^4<F_n^3.
\]
Write the candidate as $A+B+C$, with $A$ the sum above $h$
including $F_n$, $B$ the sum indexed by $J\subseteq(m,h]$, and
$0\le C\le L_m$. Here $C$ denotes a lower residual, independent
of the shift in Section~\ref{e2:head}. Put $w=h-m$. For a given upper sum we tabulate
the summands of
\[
 T=\lfloor S\sqrt A\rfloor+
 \sum_{j\in J}\left\lfloor \frac{S F_j}{2\sqrt A}\right\rfloor,\qquad
 U=\left\lceil\frac{S L_m}{2\lfloor\sqrt{F_n}\rfloor}\right\rceil+w+1.
\]
The summand at $j$ equals
$\big\lfloor\sqrt{\lfloor(SF_j)^2/(4A)\rfloor}\big\rfloor$,
so integer square roots suffice.

\begin{lemma}[Lossless square filter]\label{h:square}
Write $T=Sq+r$ with $0\le r<S$. If $A+B+C$ is a representable
square then its nonnegative root is either $q$ with $r\le S/512$
or $q+1$ with $r+U\ge S$. Its square modulo $M$ is representable
through index $11$. Both tests use only $T\bmod SM$ and $U$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{h:square}]
Taylor's formula and concavity give
\[
 T-S/512\ \le\ S\sqrt{A+B+C}\ \le\ T+U .
\]
Indeed the quadratic remainder for $B$ costs at most
$SB^2/(8A^{3/2})<S/512$. On the other side the floor errors total
less than $w+1$ and the remaining increase is at most $SC/(2\sqrt A)$.
The 57 pairs of cutoffs satisfy $0<w<24$ by direct substitution
of the two integer inequalities above, as checked in \path{check.py}.
Consequently $U\le S-64+w+1<S$ by the choice of $m$.
Writing $T=S q+r$ with $0\le r<S$, a square therefore requires
either $q$ with $r\le S/512$ or $q+1$ with $r+U\ge S$ as its root.
The square of that root modulo $M$ must be a sum of digits through
$11$ with residual in $[0,4]$ since all higher factorials
are multiples of $12!$ and $L_{11}<12!$. This last test uses greedy subtraction
at $11,10$ and a table for the remaining $5\cdot2^7$ residues.

The residue $T\bmod SM$ determines $r$ and $q\bmod M$. Each tabulated summand is
reduced modulo $SM$ and $(w+1)SM<2^{64}$, while squaring the reduced
root costs at most $M^2<2^{64}$. Batches have at most $2^{26}$ masks.
The counter is unsigned with 32 bits, so it cannot wrap.
The code checks the output capacity and aborts on overflow.
The choice of $m$ also gives $L_m<2\lfloor\sqrt{F_n}\rfloor+1$,
so the interval test after the filter has at most one candidate.
\end{proof}

\subsection{Computational record and replay}
\begin{proof}[Proof of Theorem~\ref{h:main}]
For $n\le16$ the square search enumerates all subsets above index
two and all five low residuals. For $17\le n<30$ it uses the direct
square interval test. For $30\le n\le86$ each surviving prefix
in Lemma~\ref{h:square} undergoes the exact test of
Lemma~\ref{h:interval} on $[A+B,A+B+L_m]$. For odd prime exponents
the direct search covers all indices. The saved counts are
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Computation & Range & Prefix tests\\
\midrule
CUDA and GMP replay, squares & $30\le n\le86$ & 122,713,346,048\\
Direct GMP, odd prime exponents & $3\le n\le86$ & 30,928,178\\
Direct GMP, all prime exponents & $3\le n\le68$ & 576,193,753\\
\bottomrule
\end{tabular}
\end{center}
The CUDA run used an NVIDIA GeForce RTX 3050 6GB Laptop GPU with
CuPy 14.2.0 and Python 3.14.4. Of the square prefixes, 1,428,487
survived the filter, with zero final hits in the stated range.
A second implementation in C++ with GMP reproduced all 57 SHA-256
digests and counts. A digest is taken over sorted surviving prefix
masks as unsigned little-endian 64-bit integers, with the least
significant bit for $m+1$ and the forced top bit omitted.
The two implementations share the mathematical sieve. The direct
cross-check through 68 bypasses it. The odd exponent values with
$y>1$ are $8,27,32,128,729$, the last also a square.
Of the sixteen square values only $4$ has residual $4$.
The other fifteen and the four nonsquare values therefore use
positive indices. Their greedy expansions, given in
\path{representations.csv}, have largest index at most 15.
Every higher digit is forced by the greedy criterion, and the
additional value $4$ has largest index two. This proves the
representation bound as well as the count.
\end{proof}

\begin{corollary}[Lower bounds for any subsequent terms]\label{h:next}
Any further term of OEIS A014597
is at least $\lceil\sqrt{87!}\rceil>1.4518\cdot10^{66}$.
Any further value in A025494 or
A363212 is at least $87!$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{h:next}]
Any further representable square must use an index at least 87 by
Theorem~\ref{h:main}. Positivity gives the first two bounds.
For the third, adding a unit to a positive-index sum $x$, including
the empty sum, changes its low residual from $d\in[0,3]$ to $d+1$
and leaves the higher digits unchanged. Conversely, from any square
with residual in $[1,4]$ we can subtract one unit and recover
a positive-index sum. The square search therefore gives exactly
the following $x$ through index 86.
\[
\begin{gathered}
 0,3,8,24,120,728,840,5040,45368,46224,\\
 363608,403224,3674888,1401602635448.
\end{gathered}
\]
Every further such $x$ contains a term of size at least $87!$.
\end{proof}

\begin{remark}
Bert Dobbelaere's comments of 16 September 2020 on
A014597~\cite{OEISroots} and 13 June 2023 on
A363212~\cite{OEISshift} give the respective lower bounds
$4.3\cdot10^{55}$ and $40!$. Corollary~\ref{h:next} compares
with these specific records. It leaves open whether a further
term exists.
\end{remark}

\section{Conclusions}
For positive indices the least-block recurrence excludes arbitrarily
long sums whenever the first block is sufficiently sparse and the
least index is large. For a bounded number of summands, the height arguments and the
recurrence together give conditional finiteness without restrictions
on the indices. Corollary~\ref{fact:consequences} also permits arbitrarily
many smaller terms. The polynomial count and the finite computation
are independent of the height assumptions. Section~\ref{sec:scales} gives full asymptotic
weight at separated scales under its coefficient bounds, while
Section~\ref{sec:collide} handles wider groups with a smaller
guaranteed weight. The unrestricted problem remains open, in
particular when the number of distinct limiting scales cannot
be bounded.

\section{Code and reproducibility}
The valuation recurrence and numerical cutoff use the explicit
inequalities in the text. The arguments for the gap and for signed
sums depend on the indicated cases of truncated Vojta. The proof for separated scales uses simultaneous approximation
and the prime number theorem with no numerical cutoff.
For colliding scales the prime interval and the initial edge
are obtained by counting and valuation inequalities. No finite
search or machine-generated list enters these deductions.
The computational proof of Theorem~\ref{h:main} uses the files
in \path{XIIb/factorial/} of the common Zenodo supplement~\cite{data},
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981}.
From the archive root, \texttt{bash XIIb/run.sh} compares the
record check with \path{check.txt}. Prefix this command with
\texttt{FULL=1} to repeat both C++ searches and the CPU replay,
or with \texttt{GPU=1} to repeat the CUDA run. The individual
commands below are relative to \path{XIIb/factorial/}.
\begin{itemize}
\item \path{higher.cpp} implements Lemma~\ref{h:interval} using
GMP and OpenMP. Run \texttt{./higher 86 3} for odd prime exponents
and \texttt{./higher 68 2} for all prime exponents. Compare the
sorted output lines with \path{higher86.txt} and \path{powers68.txt}
respectively, since parallel hit order can vary.
\item \path{factorial_gpu.py} enumerates squares and applies
Lemma~\ref{h:square} in a CUDA kernel. With NumPy and CuPy installed,
run \path{python3 factorial_gpu.py 86 --compare 48}. The saved
output is \path{squares86.txt}. The comparison option also tests
the unfiltered intervals through 48.
\item \path{replay.cpp} reconstructs the square sieve on the CPU
using GMP, OpenMP and OpenSSL. Compare \texttt{./replay 86}
with \path{replay86.txt} and lines 2--58 of \path{squares86.txt}.
Compile both C++ programs with a C++17 compiler on Linux with
64-bit \texttt{unsigned long}, OpenMP enabled and GMP C++ bindings.
The source headers include the compilation commands.
\item \path{check.py} checks parameters, digest agreement,
exponents, counts and representations against the saved files.
Run \texttt{python3 check.py} with assertions enabled.
The option \texttt{--export} regenerates \path{representations.csv}.
Checking records alone does not repeat the exhaustive searches.
\end{itemize}

\section*{Use of artificial intelligence}
ChatGPT and Codex assisted with literature searches, exploration and
review of arguments, preparation of computational checks and editing of the exposition.

\end{document}